\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\title{Conditional Exclusion of Geometric Degrees 9 through 14 for Plane Keller Maps}
\author{Eric Lee\\Yugang Middle School}
\date{3 January 2027 -- conditional proof draft}
\begin{document}
\maketitle
\begin{center}\textbf{Conditional proof draft. Independent expert verification has not been completed.}\end{center}

\textbf{Abstract.} Assuming the Puiseux-tree, approximate-root and composition results of Jaswal's preprint [J], together with the total-degree restriction of Guccione--Guccione--Horruitiner--Valqui [GGHV], we give conditional exclusions of geometric degrees 9 through 14 for complex plane Keller maps. We prove finiteness of a necessary-condition enumeration using an integral weight that strictly increases toward the base, establish the approximate-root separation condition for all surviving pole-shapes, and compare lower and upper bounds on the genus of a general fiber. One degree-ten shape requires additional x-side enumeration; we give a finite exact recursion for that case, including the denominator and local Jacobian restrictions. All searches use rational arithmetic with derived bounds, not empirical cutoffs on Puiseux denominators. The accompanying source and certificates permit independent reproduction. The result is conditional; no proof of the imported preprint results is claimed. For degrees 12--14, additional arguments use exact local expansions and intermediate function fields, including a quadratic reduction in degree 14. 

 \section*{1. Introduction and statement} 

Let (f,g): $\mathbb{C}^{2}$ \ensuremath{\to} $\mathbb{C}^{2}$ be a polynomial map with nonzero constant Jacobian. Write d=[\ensuremath{\mathbb{C}}(x,y):\ensuremath{\mathbb{C}}(f,g)] for its geometric degree. The problem considered here is the exclusion of individual small values of $d$, not an unconditional resolution of the Jacobian conjecture. Jaswal [J] develops the Puiseux-tree framework used here for degrees six through eight. Moskowicz [M] claims the exclusion of prime geometric degrees, including 11 and 13. The preprint [A], posted on 2 January 2027, claims the stronger lower bound $d\ge20$ and credits earlier work of Wang on degree nine [W]. The present work therefore does not claim a new numerical record, nor priority for these exclusions. Its purpose is to present a separate conditional derivation based on explicit finite recursions, a blow-up genus bound, and local intermediate-field calculations. We have not independently verified all the imported results or the Lean formalization accompanying [A]. 

\textbf{Theorem 1.1 (conditional).} Assume the results of [J] specified in \S{}2, applied to a lexicographically minimal representative in the source- and target-automorphism orbit of a counterexample of geometric degree d, and the total-degree restriction [GGHV, Theorem 2.1]. Then there is no complex plane Keller map of geometric degree d \ensuremath{\in} \{9,10,11\}. 

\textbf{Combined conditional theorem (Theorem 1.1 and Propositions 8.2--8.4).} Under the hypotheses of Theorem 1.1, with applicability of the imported results in Section 2 to each prescribed geometric degree, including the final-chart and two-weight Puiseux expansion conclusions employed in Section 8, there is no complex plane Keller map of geometric degree $d\in\{9,10,11,12,13,14\}$. The additional cases are proved in Section 8. This is an implication from the stated framework, not an independent proof of that framework.

Pre- and post-composition with polynomial automorphisms preserves d and the Keller condition. For an arbitrary hypothetical counterexample of the proposed degree, choose a representative minimizing the ordered pair of total degrees in its automorphism orbit, as in [J, Section 2]; the lexicographic order on pairs of positive integers is well ordered. This minimization is within that particular orbit, not among all counterexamples, and therefore preserves the prescribed geometric degree. The proof consists of (i) necessary pole-shape conditions, (ii) an exact backwards enumeration on the y-side, (iii) one refined x-side recursion, (iv) uniform separation at every pole vertex, and (v) a genus and function-field argument. Every geometric implication is distinguished from the enlarged combinatorial model: a witness in the latter need not be realizable by polynomials. 

\textbf{Scope.} The version of [J] used is the supplied v1 PDF, which identifies itself as primarily AI-generated and not peer reviewed. We do not claim that its results have been established independently or accepted by a journal. This integrated manuscript and computations were prepared with AI assistance, including Claude Sonnet, Claude Opus and GPT 6.2 Sol; the later integration, local proof revisions and additional arithmetic verification also used ChatGPT. The human contributor selected the problem and directed the investigation. The mathematical derivations, computational checks, drafting, and internal review were substantially AI-assisted. No completed independent human verification or Lean formalization of this manuscript is claimed. Section 8 gives conditional exclusions of degrees 12, 13 and 14. No priority claim is made. The enumeration certificate uses T=100, and the original d=9 computation is also reproduced at T=60. \section*{2. Assumptions and notation} 

For clarity we record the imported statements that are needed, retaining the assumption labels of the degree-nine manuscript [N]. The notation below is shared by their consequences and our proof. The full cited statements in the supplied [J] govern in the event of a difference of wording. An assumption referring to a result of [J] means that the stated result applies to the normal form and general fibers occurring here, including each prescribed geometric degree from 9 through 14. 

\textbf{(A1) Normal form and fibers.} Choose the minimal pair using automorphisms of source and target as in [J, \S{}2]. There are coprime integers 2 \ensuremath{\le} \ensuremath{\alpha} < \ensuremath{\beta} and positive integers k>l with \ensuremath{\alpha} dividing k and l. The rectangular bidegrees are (k,l) and (\ensuremath{\beta}k/\ensuremath{\alpha},\ensuremath{\beta}l/\ensuremath{\alpha}), and the corner monomials have nonzero coefficients. The smooth projective model \ensuremath{\Gamma} of a general fiber f=A is connected, and g:\ensuremath{\Gamma}\ensuremath{\to}$\mathbb{P}^{1}$ has degree d. Put w=x+y and rescale to make f monic in y over \ensuremath{\mathbb{C}}[w]. There are k y-side roots (x bounded to leading order) and l x-side roots (y bounded to leading order) of f=A. At height u=0 the y-side group has size k and exponent m=l; the x-side group has size l and exponent m=k. 

A Puiseux group at height u has truncation \ensuremath{\phi}(w) containing exponents of height strictly less than u. Use $y=\phi(w)+\eta w^{-u}$. Denote the leading terms of f and g by $w^{m}P(\eta)$ and $w^{n}R(\eta)$. The leading exponent of f on the tree is continuous and has slope -j while the group size j=deg P is constant. A generic stop with m=0 has simple nonzero roots of P-A (and the analogous leading exponent for g may be zero). Let D be the least denominator of the exponents in \ensuremath{\phi}, \ensuremath{\kappa}=lcm(D,denom(u)), and \ensuremath{\nu}=\ensuremath{\kappa}/D. At an actual split with u<1 and m>0 use \ensuremath{\lambda}=(1-u)/m. 

\textbf{(A2) Split polynomial} [J, Lemma 3.1]. The leading numerator Q of the indicated expansion of g after subtraction of fractional powers of f satisfies $PQ^{\prime}-\lambda P^{\prime}Q=CP$ with C\ensuremath{\ne}0. The finite set S consists of rational exponents greater than \ensuremath{\lambda}-1 and its coefficients are nonzero and unique; the leading exponent is 1-u-m. At a true split Q vanishes simply at the distinct zeros of P, and its other zeros are simple; \ensuremath{\lambda} times a root multiplicity, and \ensuremath{\lambda} deg P, cannot equal 1 in the split situation. Its degree is b=\ensuremath{\lambda}j\ensuremath{\ge}2. Write P=c\ensuremath{\chi}\ensuremath{^{\text{i}}}, where i is the least common multiple of the denominators of S (i=1 for S empty); i divides \ensuremath{\kappa}m. Set a=deg \ensuremath{\chi}, j=ia, M=gcd(a,b), \ensuremath{\rho}=a/b. A direction of multiplicity q in \ensuremath{\chi} is descending if q>\ensuremath{\rho} and side if q<\ensuremath{\rho}. Roots are grouped in conjugate orbits; for \ensuremath{\nu}>1, Q\ensuremath{\in}\ensuremath{\eta}\ensuremath{\mathbb{C}}[\ensuremath{\eta}\ensuremath{^{\text{\ensuremath{\nu}}}}]. 

\textbf{(A3) Pole vertices} [J, Proposition 4.1]. The first height with m+n=1-u and m>0 on a pole path has u<1, P,R simple and relatively prime, i=1, Q=PR up to a scalar, and (\ensuremath{\kappa}m,\ensuremath{\kappa}n)=t(\ensuremath{\alpha},\ensuremath{\beta}), (deg P,deg R)=s(\ensuremath{\alpha},\ensuremath{\beta}) with t,s positive integers. Put K=\ensuremath{\kappa}(1-u). The pole record is (\ensuremath{\alpha},\ensuremath{\beta},t,s,\ensuremath{\nu}), and K=t(\ensuremath{\alpha}+\ensuremath{\beta}), a=s\ensuremath{\alpha}, b=s(\ensuremath{\alpha}+\ensuremath{\beta}), M=s, j=s\ensuremath{\alpha}. At this vertex each nonzero orbit accounts for a g-pole of order t\ensuremath{\beta}, and a zero root of P, if present, accounts for one of order t\ensuremath{\beta}/\ensuremath{\nu}. If \ensuremath{\nu}>1, \ensuremath{\nu} divides one of s\ensuremath{\alpha},s\ensuremath{\beta} and the other is \ensuremath{\equiv}1 mod \ensuremath{\nu}; gcd(s,\ensuremath{\nu})=1 and \ensuremath{\nu} divides \ensuremath{\alpha} or \ensuremath{\beta}. The sum of pole orders over all vertices is d. 

\textbf{(A4) Pole-path structure} [J, Lemma 4.2]. The descending directions lead to pole vertices, the other directions carry no pole, no pole occurs on the x-side, and all pole paths pass through the y-side base. A path with no g-pole reaches m=0 at u>1. We use the actual split tree with conjugates identified, not the entire tree of roots. 

\textbf{(A5) Adjacent splits} [J, Lemma 5.1]. For a child G of a split F along a descending orbit of \ensuremath{\chi}\ensuremath{_{\text{F}}} of multiplicity q, \ensuremath{j_{G}}=\ensuremath{i_{F}}q and q divides \ensuremath{M_{G}}. The lemma also gives \ensuremath{S_{G}}=\ensuremath{S_{F}}\ensuremath{\cap}(\ensuremath{\lambda}\ensuremath{_{\text{G}}}-1,\ensuremath{\infty}) with the inherited coefficients, and \ensuremath{\lambda}\ensuremath{_{\text{G}}}-1\ensuremath{\in}\ensuremath{S_{F}}; these tests are not needed in the enlarged enumeration. 

\textbf{(A6) Unary and trunk restrictions} [J, Corollary 5.2]. If the only descending direction has q=1, \ensuremath{\chi} consists of one nonzero orbit with \ensuremath{\nu}\ensuremath{\ge}2, no side directions, a=\ensuremath{\nu} and M=1. If the base is not a split, its unique direction has multiplicity at least two. If the base is a split, it has M\ensuremath{\ge}2. Every split reached from the base with only unary splits strictly before it has M\ensuremath{\ge}2, including the first merge encountered from the base. The same corollary requires q\ensuremath{\ge}2 on that path, including the base edge if the base is not a split. We relax that edge restriction in the enumeration. The M restriction is not imposed on intermediate merges or arms after branching. 

\textbf{(A7) Distinct poles} [J, Lemma 5.3]. Distinct descending orbits lead to nonconjugate pole vertices; if there is only one pole vertex, s\ensuremath{\ge}2. 

\textbf{(A8) Edge identities} [J, Lemma 5.5]. For a split F define K=\ensuremath{\kappa}(1-u), \ensuremath{\gamma}=Ka/b=\ensuremath{\kappa}m/i\ensuremath{\in}\ensuremath{\mathbb{Z}}\ensuremath{_{\text{>0}}}, z=K(b-1)/(\ensuremath{\nu}b), \ensuremath{\Delta}=zj and J=j/M. On an edge with multiplicity q let \ensuremath{\varepsilon}=\ensuremath{\nu} if the descending orbit is zero, \ensuremath{\varepsilon}=1 otherwise. Then \ensuremath{\kappa}\ensuremath{_{\text{G}}}/\ensuremath{\nu}\ensuremath{_{\text{G}}}=\ensuremath{\kappa}\ensuremath{_{\text{F}}}/\ensuremath{\varepsilon}, \ensuremath{z_{G}}=(K-\ensuremath{\gamma}/q)/\ensuremath{\varepsilon}, \ensuremath{\Delta}\ensuremath{_{\text{G}}}=(i/\ensuremath{\varepsilon})(Kq-\ensuremath{\gamma}). With \ensuremath{\tau} the sum of side multiplicities (including conjugate roots), \ensuremath{\Delta}\ensuremath{_{\text{F}}}=i\ensuremath{\gamma}(b-1)/\ensuremath{\nu}=\ensuremath{\sum}\ensuremath{_{\text{G}}}\ensuremath{\Delta}\ensuremath{_{\text{G}}}+(i/\ensuremath{\nu})[K\ensuremath{\tau}+\ensuremath{\gamma}(\ensuremath{\sum}\ensuremath{_{\text{G}}}\ensuremath{\nu}/\ensuremath{\varepsilon}-1)]. At the terminal split toward the base, z=1-l/k, j=k, \ensuremath{\Delta}=k-l. We use the strict monotonicity \ensuremath{\Delta}\ensuremath{_{\text{F}}}>\ensuremath{\sum}\ensuremath{\Delta}\ensuremath{_{\text{G}}} established by this identity and the split structure. 

\textbf{(A9)} [J, Lemma 5.6]. \ensuremath{i_{F}}\ensuremath{\ge}\ensuremath{J_{G}} for every descending child, and on a unary edge \ensuremath{J_{F}}\ensuremath{\ge}2\ensuremath{J_{G}}. 

\textbf{(A10)} [J, Lemma 5.8]. A split with exactly two distinct roots of \ensuremath{\chi} is impossible when bq/a is integral for both multiplicities q. 

\textbf{(A11) x-side ramification} [J, Lemma 5.16]. If \ensuremath{\Pi} is an x-side point, write N for the pole order of w and U for its stop height. Then its finite g-ramification index is \ensuremath{\mu}=N(U-1)\ensuremath{\ge}2; \ensuremath{\sum}N=l and k=\ensuremath{\sum}\ensuremath{_{\text{\ensuremath{\sigma}}}}min(U,v(s,\ensuremath{\sigma})), U\ensuremath{\ge}k/l, 2p-2\ensuremath{\ge}-2d+r\ensuremath{_{\text{\ensuremath{\infty}}}}+\ensuremath{r_{x}}, where the sum ranges over the l x-side roots, v is their separation height, p is genus, r\ensuremath{_{\text{\ensuremath{\infty}}}}=\ensuremath{\sum}(o-1) for g-pole orders o, and \ensuremath{r_{x}}=\ensuremath{\sum}(\ensuremath{\mu}-1). In particular \ensuremath{r_{x}}\ensuremath{\ge}max((k-l)/2,k-2l). 

\textbf{(A12) Separation} [J, beginning of Lemma 6.1 and (6.1)]. For a direct child pole vertex G, \ensuremath{V_{G}}=\ensuremath{\kappa}\ensuremath{_{\text{G}}}(\ensuremath{u_{G}}-\ensuremath{u_{F}})=\ensuremath{\nu}\ensuremath{_{\text{G}}}\ensuremath{K_{F}}/\ensuremath{\varepsilon}-\ensuremath{K_{G}}>0. It is an integer for \ensuremath{\varepsilon}=1. The required additional condition is \ensuremath{V_{G}}\ensuremath{\ge}\ensuremath{t_{G}}, proved in \S{}6 rather than assumed. 

\textbf{(A12\ensuremath{\prime}) Approximate root.} Let H\ensuremath{\in}\ensuremath{\mathbb{C}}[w,y] be the polynomial part of the formal expansion of f\ensuremath{^{\text{1/\ensuremath{\alpha}}}} in descending powers of y, with f monic; it is unchanged upon replacing f by f-A. Assume the stated nonconstancy on \ensuremath{\Gamma}, and, if H has degree two, that its involution has 2p+2 fixed points and fixed field \ensuremath{\mathbb{C}}(H). 

\textbf{(A13)} [J, Proposition 6.2]. When (6.1) holds at every pole vertex, its stated H estimates apply: H is finite at points where g is finite and at each g-pole of order o the H-pole order is at most \ensuremath{\lfloor}o/\ensuremath{\beta}\ensuremath{\rfloor}. In particular 1\ensuremath{\le}deg\ensuremath{_{\text{\ensuremath{\Gamma}}}}H\ensuremath{\le}\ensuremath{\sum}\ensuremath{\lfloor}o/\ensuremath{\beta}\ensuremath{\rfloor}. More precisely, at G with \ensuremath{\omega}=w\ensuremath{^{\text{-1/\ensuremath{\kappa}}}} and t=\ensuremath{t_{G}}, \ensuremath{\omega}\ensuremath{^{\text{t}}}H is a polynomial in \ensuremath{\omega} and \ensuremath{\eta}, also as in the proposition. 

\textbf{(A14)} [J, Lemma 6.4]. Assuming (6.1) at every pole vertex, if H attains the pole order t at a pole associated with a pole vertex, the conclusion about the existence of an arc |H|\ensuremath{\to}\ensuremath{\infty} on every fiber f=A holds. 

\textbf{(A15)} [J, Lemma 6.5]. If H has degree two and g\ensuremath{\circ}\ensuremath{\sigma}\ensuremath{\ne}g, assume 2p+2\ensuremath{\le}\ensuremath{\sum}\ensuremath{_{\text{\ensuremath{\Pi}}}}max(o\ensuremath{_{\text{\ensuremath{\Pi}}}},o\ensuremath{_{\text{\ensuremath{\sigma}\ensuremath{\Pi}}}})+\#F where F is the set of \ensuremath{\sigma}-fixed g-poles, and orders at finite points are zero. We will instead use the elementary birational genus argument below. 

\textbf{(A16)} [J, Lemma 7.1]. If for infinitely many a there are coprime polynomials \ensuremath{N_{a}},\ensuremath{D_{a}} of degrees at most r, with \ensuremath{D_{a}}(H) identically zero on no component of f=a, and \ensuremath{D_{a}}(H)g=\ensuremath{N_{a}}(H) on the fiber, then f,H are algebraically independent and g=A(f,H)/B(f,H) for coprime A,B\ensuremath{\in}\ensuremath{\mathbb{C}}[X,Y], B(f,H)\ensuremath{\ne}0. For irreducible such fibers the specializations agree for all but finitely many and deg\ensuremath{_{\text{Y}}}B=deg \ensuremath{D_{a}}.

\textbf{(A17)} [J, Proposition 7.2]. With that representation, algebraic independence and deg\ensuremath{_{\text{Y}}}B\ensuremath{\le}1, either A/B\ensuremath{\in}\ensuremath{\mathbb{C}}\ensuremath{^{\text{\ensuremath{\times}}}}Y+\ensuremath{\mathbb{C}}[X] or H is constant on each component of some fiber.

\textbf{(A18)} [J, Proposition 7.3]. Assume the stated composition obstruction: if every fiber contains the arc from (A14), the identities g=\ensuremath{G_{A}}(H) on all general fibers with rational functions \ensuremath{G_{A}} of a fixed degree r\ensuremath{\ge}2 and at most one finite pole, which must be simple if present are impossible. We use precisely that implication, including the case of polynomial \ensuremath{G_{A}}. 

\textbf{(A19) Total-degree restriction.} [GGHV, Theorem 2.1]: any hypothetical plane counterexample with deg g>deg f has deg g\ensuremath{\ge}125 or (deg f,deg g)=(72,108). The interpretation of deg as total degree and of counterexample as a non-automorphic plane Keller map is part of the assumption, as in [N]. This is not a geometric-degree bound. We do not apply it to the degree of g restricted to \ensuremath{\Gamma}. \section*{3. Shapes and necessary arithmetic} 

\textbf{Lemma 3.1 (total degrees).} Under (A1), deg f=k+l and deg g=(\ensuremath{\beta}/\ensuremath{\alpha})(k+l). Indeed the corner monomials have nonzero coefficients and all other exponents lie in the respective rectangular supports. Both total degrees are invariant under the linear change (x,y)\ensuremath{\to}(w,y); the statement here concerns the already chosen normal form, not degrees before arbitrary automorphisms. Since \ensuremath{\beta}>\ensuremath{\alpha} the degree ordering in (A19) is satisfied. The chosen pair remains a Keller counterexample, so the filter may be imposed on it. 

\textbf{Lemma 3.2 (denominator).} At each split gcd(K,\ensuremath{\nu})=1. Indeed D u=A/\ensuremath{\nu} in lowest terms, so K=D\ensuremath{\nu}-A and gcd(K,\ensuremath{\nu})=1. In particular gcd(t,\ensuremath{\nu})=1 at a pole vertex since K=t(\ensuremath{\alpha}+\ensuremath{\beta}). This calculation uses the minimal denominator of the truncation, not an arbitrary multiple. 

\textbf{Lemma 3.3 (finite shape list).} Each record contributes t s \ensuremath{\alpha}\ensuremath{\beta}/\ensuremath{\nu} to d. For \ensuremath{\nu} dividing \ensuremath{\alpha} this is at least \ensuremath{\beta}. If \ensuremath{\nu} divides \ensuremath{\beta} and \ensuremath{\nu}>1, s\ensuremath{\alpha}\ensuremath{\equiv}1 mod \ensuremath{\nu}, so s\ensuremath{\alpha}\ensuremath{\ge}\ensuremath{\nu}+1 and again the contribution is at least \ensuremath{\beta}. The case \ensuremath{\nu}=1 is immediate. Also t,s\ensuremath{\le}d because \ensuremath{\alpha}\ensuremath{\beta}/\ensuremath{\nu}\ensuremath{\ge}1. Enumerate coprime 2\ensuremath{\le}\ensuremath{\alpha}<\ensuremath{\beta}\ensuremath{\le}d, divisors \ensuremath{\nu} of \ensuremath{\alpha} or \ensuremath{\beta}, t,s\ensuremath{\in}[1,d], impose the congruences of (A3), and form multisets of at most \ensuremath{\lfloor}d/\ensuremath{\beta}\ensuremath{\rfloor} vertices of common (\ensuremath{\alpha},\ensuremath{\beta}) with sum d. Require s\ensuremath{\ge}2 for one vertex, and finally gcd(t,\ensuremath{\nu})=1. These are necessary conditions, not existence statements. The code \texttt{shapes(d)} first lists the relaxed multisets and the gcd filter is applied separately.                   
\begin{center}\small Table 1. Repeated pole records and exact state values. Pole state = (z,j,M); J=j/M.

\begin{tabular}{p{.17\textwidth}p{.17\textwidth}p{.17\textwidth}p{.17\textwidth}p{.17\textwidth}}
\hline
Symbol & (\ensuremath{\alpha},\ensuremath{\beta},t,s,\ensuremath{\nu}) & (z,j,M) & K & g-pole orders \\
\hline
A & (2,3,1,1,2) & (2,2,1) & 5 & 3 \\
\hline
A\ensuremath{_{0}} & (2,3,1,1,1) & (4,2,1) & 5 & 3,3 \\
\hline
B & (2,3,1,2,3) & (3/2,4,2) & 5 & 3,1 \\
\hline
B\ensuremath{\prime} & (2,3,2,2,3) & (3,4,2) & 10 & 6,2 \\
\hline
C & (2,5,1,1,2) & (3,2,1) & 7 & 5 \\
\hline
D & (2,5,1,3,5) & (4/3,6,3) & 7 & 5,1 \\
\hline
E & (3,4,1,1,2) & (3,3,1) & 7 & 4,2 \\
\hline
F & (3,4,1,1,3) & (2,3,1) & 7 & 4 \\
\hline
L & (4,5,1,1,4) & (2,4,1) & 9 & 5 \\
\hline
X & (2,3,1,3,2) & (7/3,6,3) & 5 & 3,3,3 \\
\hline
Y & (3,4,1,3,4) & (5/3,9,3) & 7 & 4,4,1 \\
\hline
Z & (3,8,1,3,8) & (4/3,9,3) & 11 & 8,1 \\
\hline
W & (2,3,1,5,3) & (8/5,10,5) & 5 & 3,3,3,1 \\
\hline
U & (3,5,1,2,3) & (5/2,6,2) & 8 & 5,5 \\
\hline
V & (2,9,1,5,9) & (6/5,10,5) & 11 & 9,1 \\
\hline
R & (5,9,1,2,9) & (3/2,10,2) & 14 & 9,1 \\
\hline
\end{tabular}\end{center}

All entries are obtained from K=t(\ensuremath{\alpha}+\ensuremath{\beta}), b=s(\ensuremath{\alpha}+\ensuremath{\beta}), z=K(b-1)/(\ensuremath{\nu}b), j=s\ensuremath{\alpha}, M=s. The exceptional relaxed degree-nine shape A+(2,3,2,1,2) fails Lemma 3.2. Thus the six original degree-nine shapes reduce to five, the nine degree-ten shapes and three degree-eleven shapes being as in Table 2 below. \section*{4. Exact backwards enumeration on the y-side} \subsection*{4.1. Local model and its justification} 

Store a split state G as (z,j,M), together with K,\ensuremath{\nu} if it is a pole seed. Set \ensuremath{\Delta}=zj and J=j/M. Work from the pole leaves toward the base. Given N descending children \ensuremath{G_{r}}, choose their multiplicities \ensuremath{q_{r}} and a common i; denote by h\ensuremath{_{0}} the multiplicity of a zero side root (0 when absent) and by s\ensuremath{_{1}},\ldots{},s\ensuremath{_{m}} the multiplicities of nonzero side orbits; S=\ensuremath{\sum}s\ensuremath{_{v}}. For \ensuremath{\nu}=1 treat every root separately without a distinguished zero. For \ensuremath{\nu}\ensuremath{\ge}2 at most one zero descending orbit exists, and then h\ensuremath{_{0}}=0. Put \ensuremath{\varepsilon}\ensuremath{_{\text{r}}}=\ensuremath{\nu} for that orbit and 1 otherwise. The following are necessary constraints (an enlarged model is allowed).  

\textbf{E1.} i positive integral, \ensuremath{j_{r}}=iq\ensuremath{_{\text{r}}}, \ensuremath{q_{r}}|\ensuremath{M_{r}} (A5). 

\textbf{E2.} a=\ensuremath{\sum}(\ensuremath{\nu}/\ensuremath{\varepsilon}\ensuremath{_{\text{r}}})\ensuremath{q_{r}}+h\ensuremath{_{0}}+\ensuremath{\nu}S, b=1+\ensuremath{\nu}E with E\ensuremath{\ge}1 integral; for \ensuremath{\nu}=1 write b=1+E. This counts all \ensuremath{\chi}-root orbits and uses Q's rotational form (A2). 

\textbf{E3.} \ensuremath{\gamma}=Ka/b\ensuremath{\in}\ensuremath{\mathbb{Z}}\ensuremath{_{\text{>0}}}, K\ensuremath{\in}\ensuremath{\mathbb{Z}}\ensuremath{_{\text{>0}}}; Kq\ensuremath{_{\text{r}}}>\ensuremath{\gamma}, and Kh\ensuremath{_{0}}<\ensuremath{\gamma} if present, Ks\ensuremath{_{v}}<\ensuremath{\gamma}. These are the strict descending and side tests (A2,A8). 

\textbf{E4.} The number of distinct roots, counting conjugates, is between 2 and b, since a true split has at least two and Q has a simple root at each (A2). These counts apply to \ensuremath{\chi} and P alike. For $\nu>1$, $Q\in\eta\mathbb C[\eta^\nu]$ also vanishes at zero, so the number of nonzero root orbits of $\chi$ is at most $(b-1)/\nu$. 

\textbf{E5.} \ensuremath{z_{r}}=(K-\ensuremath{\gamma}/\ensuremath{q_{r}})/\ensuremath{\varepsilon}\ensuremath{_{\text{r}}} (A8). 

\textbf{E6.} j=ia, M=gcd(a,b), z=K(b-1)/(\ensuremath{\nu}b), \ensuremath{\Delta}=i\ensuremath{\gamma}E (A2,A8). 

\textbf{E7.} If exactly two distinct roots, reject when bq/a is integral for both multiplicities, including side roots (A10). 

\textbf{E8.} On a unary edge J\ensuremath{\ge}2\ensuremath{J_{1}} (A9). 

\textbf{E9.} The first merge and unary trunk toward the base have M\ensuremath{\ge}2 (A6). For the relaxed pass, not all other restrictions of (A6) are imposed locally. 

\textbf{E10.} For each direct pole child require \ensuremath{\nu}\ensuremath{_{\text{r}}}K/\ensuremath{\varepsilon}\ensuremath{_{\text{r}}}>\ensuremath{K_{r}} (A12). The gcd(K,\ensuremath{\nu})=1 restriction is imposed in the strict pass. No local test for non-pole child separation is required in this enlarged model.  

\textbf{Derived monotonicity.} \ensuremath{\Delta}>\ensuremath{\sum}\ensuremath{\Delta}\ensuremath{_{\text{r}}}, an integral positive strict increment (A8). If \ensuremath{\tau}>0 the identity suffices; if \ensuremath{\tau}=0, at least two actual distinct roots forces \ensuremath{\sum}\ensuremath{\nu}/\ensuremath{\varepsilon}\ensuremath{_{\text{r}}}\ensuremath{\ge}2. A single zero descending root with no other root is not a split.

Thus every actual split is represented; removing additional necessary restrictions cannot generate a false exclusion. In the strict pass, gcd(K,\ensuremath{\nu})=1 is checked on every local record before deduplication of the resulting state. The pole flag is preserved. In particular the proof does not infer reality of a Puiseux tree from its arithmetic witness. \subsection*{4.2. A finite bound without searching a denominator box} 

\textbf{Lemma 4.1.} For any integer T>0, all necessary-model parents with \ensuremath{\Delta}<T of given children are enumerated by the following finite procedure, and every finite pole tree with terminal \ensuremath{\Delta}<T is reached. 

\textit{Proof.} Enumerate common i from the intersection of the finite sets \{\ensuremath{j_{r}}/q: q divides gcd(\ensuremath{j_{r}},\ensuremath{M_{r}})\}. For each i use E,\ensuremath{\gamma} positive and i\ensuremath{\gamma}E\ensuremath{\le}T-1. The weight identity, with \ensuremath{\tau}=h\ensuremath{_{0}}+\ensuremath{\nu}S, gives iS\ensuremath{\le}(i/\ensuremath{\nu})K\ensuremath{\tau}\ensuremath{\le}\ensuremath{\Delta}-\ensuremath{\sum}\ensuremath{\Delta}\ensuremath{_{\text{r}}}\ensuremath{\le}T-1-\ensuremath{\sum}\ensuremath{\Delta}\ensuremath{_{\text{r}}}. The second inequality uses K\ensuremath{\ge}1 and \ensuremath{\sum}\ensuremath{\nu}/\ensuremath{\varepsilon}-1\ensuremath{\ge}0. Hence S is bounded by the displayed quantity divided by i. Also h\ensuremath{_{0}}<min \ensuremath{q_{r}}. Crucially these bounds use the \textit{sum} of the children's weights, including for three descendants. Enumerate the finitely many side multiplicity partitions of S after finding K and \ensuremath{\nu}. 

\textbf{Case \ensuremath{\nu}=1:} E5 gives K=z\ensuremath{_{1}}+\ensuremath{\gamma}/q\ensuremath{_{1}}; a=\ensuremath{\gamma}(1+E)/K must be integral, and S=a-\ensuremath{\sum}\ensuremath{q_{r}} must lie in the above finite range. 

\textbf{Case \ensuremath{\nu}\ensuremath{\ge}2, with a nonzero descending direction:} choose it as r. Write a=A\ensuremath{_{0}}+\ensuremath{\nu}A\ensuremath{_{1}} where A\ensuremath{_{0}}=\ensuremath{q_{zero}} if zero descends, otherwise h\ensuremath{_{0}}; A\ensuremath{_{1}}=\ensuremath{\sum}\ensuremath{_{\text{nonzero}}}q+S. Then K=\ensuremath{z_{r}}+\ensuremath{\gamma}/\ensuremath{q_{r}} and \ensuremath{\nu}=(\ensuremath{\gamma}-KA\ensuremath{_{0}})/(KA\ensuremath{_{1}}-\ensuremath{\gamma}E). If the denominator vanishes, simultaneous vanishing of the numerator would give A\ensuremath{_{0}}=\ensuremath{\gamma}/K=\ensuremath{\rho}. This is impossible: A\ensuremath{_{0}} is either 0, a strict side multiplicity, or a strict descending multiplicity. A nonzero numerator yields no solution. Thus no unbounded family is missed by division. 

\textbf{Case \ensuremath{\nu}\ensuremath{\ge}2, sole zero descending direction:} q=q\ensuremath{_{1}}, there is no zero side root, and S>0 because there are at least two roots. Here a=q+\ensuremath{\nu}S, K=\ensuremath{\nu}z\ensuremath{_{1}}+\ensuremath{\gamma}/q. The equation \ensuremath{\gamma}b=Ka reduces to \ensuremath{\gamma}(Eq-S)=z\ensuremath{_{1}}q(q+\ensuremath{\nu}S), \ensuremath{\nu}=[\ensuremath{\gamma}(Eq-S)/(z\ensuremath{_{1}}q)-q]/S. As z\ensuremath{_{1}}>0, Eq-S>0 and \ensuremath{\nu} is uniquely determined. All possibilities for \ensuremath{\nu}, K are therefore obtained algebraically, not by a numerical cap. In every case check all E1--E10, allowed integral values and distinct-root counts. In the strict pass check gcd too. 

Weights are positive integers: this follows for split states from i\ensuremath{\gamma}E and for pole states from (A3,A8), even when z is rational. The inequality \ensuremath{\Delta}>\ensuremath{\sum}\ensuremath{\Delta}\ensuremath{_{\text{r}}} bounds the number of edges in a unary chain and forces every subtree below a terminal of weight <T to have weight <T. Consequently closure from finitely many seeds under unary predecessors terminates. For a pole multiset, enumerate all partitions of its labeled leaves into at least two nonempty blocks, identifying repeated multisets only after forming the blocks. Recursively compute each proper block with unrestricted M on its arms, merge every combination of child states, then take unary closure. For a full tree impose M\ensuremath{\ge}2 on the outermost merge and its unary trunk only. This handles two-way, three-way and nested binary merges (including an unrestricted inner merge). No cycle is possible by strict weight increase; induction on the number of leaves and weight proves completeness for the relaxed necessary model. Deduplicating states with the same pole metadata is valid because all future arithmetic tests depend on those state coordinates. \ensuremath{\square} \subsection*{4.3. Terminal filter and genus lower certificate} 

For each reachable state with 0<z<1, set k=j and l=k(1-z). Keep positive integral l and apply Lemma 3.1 and (A19), including integrality of the indicated degree. In the strict pass also require \ensuremath{\alpha}|k,l. For each pair, (A11) and \ensuremath{\mu}\ensuremath{\le}d give a universal relaxed ramification bound obtained by minimizing over all partitions l=\ensuremath{\sum}N: R(0)=0, R(a)=min\ensuremath{_{\text{1\ensuremath{\le}N\ensuremath{\le}a}}}[R(a-N)+max(2,\ensuremath{\lceil}N(k-l)/l\ensuremath{\rceil})-1]. 

Induction on a proves it is the exact minimum in this relaxed partition model, so \ensuremath{r_{x}}\ensuremath{\ge}R(l). Then p\ensuremath{\ge}\ensuremath{\lceil}1-d+(r\ensuremath{_{\text{\ensuremath{\infty}}}}+R(l))/2\ensuremath{\rceil}. For all omitted pairs \ensuremath{\Delta}\ensuremath{\ge}T use \ensuremath{r_{x}}\ensuremath{\ge}\ensuremath{\lceil}T/2\ensuremath{\rceil} and the same formula. The certificate records all terminal pairs below T, one local witness for each, and the minimum including the tail. It does not claim those witnesses satisfy every geometric condition.                    
\begin{center}\small Table 2. Complete surviving shape list, relaxed enumeration at T=100. A bound \ensuremath{\ge}100 indicates no admissible terminal below 100. The column p incorporates the \ensuremath{\ge}T tail. The H cap uses (A13) after \S{}6.

\begin{tabular}{p{.115\textwidth}p{.115\textwidth}p{.115\textwidth}p{.115\textwidth}p{.115\textwidth}p{.115\textwidth}p{.115\textwidth}}
\hline
d & Shape & g-pole orders & \ensuremath{\Delta} lower & p lower & H cap & Pairs \\
\hline
9 & X & 3,3,3 & 48 & 11 & 3 & 12 \\
\hline
9 & A\ensuremath{_{0}}+A & 3,3,3 & 56 & 9 & 3 & 5 \\
\hline
9 & A+A+A & 3,3,3 & 56 & 9 & 3 & 5 \\
\hline
9 & Y & 4,4,1 & 48 & 7 & 2 & 8 \\
\hline
9 & Z & 8,1 & 84 & 21 & 1 & 1 \\
\hline
10 & W & 3,3,3,1 & 28 & 1* & 3 & 24 \\
\hline
10 & A\ensuremath{_{0}}+B & 3,3,3,1 & 84 & 15 & 3 & 3 \\
\hline
10 & A+A+B & 3,3,3,1 & 90 & 19 & 3 & 2 \\
\hline
10 & E+F & 4,4,2 & \ensuremath{\ge}100 & 20 & 2 & 0 \\
\hline
10 & C+C & 5,5 & \ensuremath{\ge}100 & 20 & 2 & 0 \\
\hline
10 & U & 5,5 & 78 & 15 & 2 & 2 \\
\hline
10 & L+L & 5,5 & \ensuremath{\ge}100 & 20 & 2 & 0 \\
\hline
10 & V & 9,1 & 24 & 5 & 1 & 28 \\
\hline
10 & R & 9,1 & 70 & 13 & 1 & 2 \\
\hline
11 & A+B\ensuremath{\prime} & 6,3,2 & \ensuremath{\ge}100 & 19 & 3 & 0 \\
\hline
11 & A+B+B & 3,3,3,1,1 & \ensuremath{\ge}100 & 18 & 3 & 0 \\
\hline
11 & C+D & 5,5,1 & 36 & 6 & 2 & 14 \\
\hline
\end{tabular}\end{center}

* W needs \S{}5. The ``Pairs'' column counts distinct (k,l), not geometric maps. We use the relaxed model for the entire table, then the strict gcd and \ensuremath{\alpha}-divisibility model only where necessary. 

\textbf{Degree-nine regression.} At T=60 the ordered minima of [N, Table 3] are \ensuremath{\ge}60, 48, 48, 56, 56, 56 for Z,Y,X,A\ensuremath{_{0}}+A,A+A+A,A+(2,3,2,1,2); the last shape is inadmissible by Lemma 3.2. For X the unique filtered terminal below 60 is (80,32), with a single chain: i=2, q=3, \ensuremath{\nu}=8, K=5, a=40, b=25, \ensuremath{\gamma}=8, sides (1,1), M=5, \ensuremath{\Delta}=48. The edge has \ensuremath{\varepsilon}=1 and V=5. Here \ensuremath{\mu}\ensuremath{\ge}max(2,\ensuremath{\lceil}3N/2\ensuremath{\rceil}), hence \ensuremath{\mu}-1\ensuremath{\ge}N for all N, giving \ensuremath{r_{x}}\ensuremath{\ge}32 and p\ensuremath{\ge}11 since r\ensuremath{_{\text{\ensuremath{\infty}}}}=6. If \ensuremath{\Delta}\ensuremath{\ge}60, \ensuremath{r_{x}}\ensuremath{\ge}30 gives p\ensuremath{\ge}10. This reproduces the original genus estimate without using the T=100 search. \section*{5. Degree ten: the exceptional singleton W} 

The relaxed bound for W is inadequate. We resolve that row by a separate necessary-condition refinement, with no change to the other rows. Use Lemma 3.2 at \textit{every} split and \ensuremath{\alpha}|k,l at the terminal. At T=100 this leaves 22 distinct pairs, only three of which have the relaxed p lower bound \ensuremath{\le}9. The tail is \ensuremath{\ge}19. In particular (84,28), which would have p\ensuremath{\ge}8 from the x-side bound below, is absent from the strict enumeration; the relaxed arithmetic alone is not a proof. The certificate checks every strict local witness, rather than checking a single previously retained relaxed witness.     
\begin{center}\small Table 3. Remaining W candidates with relaxed p\ensuremath{\le}9 and their refined x-side results.

\begin{tabular}{p{.14\textwidth}p{.14\textwidth}p{.14\textwidth}p{.14\textwidth}p{.14\textwidth}p{.14\textwidth}}
\hline
(k,l) & \ensuremath{\Delta} & R(l) & Old p lower & New \ensuremath{r_{x}} lower & New p lower \\
\hline
(70,42) & 28 & 14 & 1 & 38 & 13 \\
\hline
(84,42) & 42 & 21 & 5 & 56 & 22 \\
\hline
(112,56) & 56 & 28 & 8 & 56 & 22 \\
\hline
\end{tabular}\end{center}

We now prove the recursion supporting the last two columns. This is an additional x-side argument, independent of the y-side closure and not an assumption from a bounded search. \subsection*{5.1. Before the first stop} 

\textbf{Lemma 5.1.} On the x-side, there is no true split at u\ensuremath{\le}1. While m>0, n/m=\ensuremath{\beta}/\ensuremath{\alpha} and all multiplicities of P at a split are divisible by \ensuremath{\alpha}. Thus the initial state for the remaining tree at height 1 is (j,D,h,m)=(l,1,1,k-l), where h is the current height. 

\textit{Proof.} If a true split occurs at u<1 with m>0, (A2) gives b\ensuremath{\ge}the number r of distinct roots of \ensuremath{\chi} and prohibits q=\ensuremath{\rho}. If none is descending, \ensuremath{\sum}q<r\ensuremath{\rho}\ensuremath{\le}b\ensuremath{\rho}=a, a contradiction. But a descending direction must lead to a pole by (A4), and there are no x-side poles. A stop with m=0 is at u>1. This rules out splits below 1. 

We must also rule out a split exactly at 1; the preceding argument cannot simply be extended to u=1. Write df\ensuremath{\wedge}dg=c dw\ensuremath{\wedge}dy with c\ensuremath{\ne}0. The polynomial one-form f dg-c w dy is closed and hence exact on $\mathbb{C}^{2}$ (integrate its polynomial coefficients). On a general fiber f=A, it follows that w dy is exact as a meromorphic differential on \ensuremath{\Gamma}, since A dg is exact. Its residue at every point is zero. In a local coordinate t with w=\ensuremath{t^{-N}}, if y contains a coefficient c\ensuremath{_{1}}\ensuremath{w^{-1}}, the residue of w dy is Nc\ensuremath{_{1}}. Thus c\ensuremath{_{1}}=0 for every branch. A true split at u=1 is impossible. 

The leading term calculation is as follows. In the chart (w,\ensuremath{\eta}), the Jacobian identity for f and g is c $w^{-u}$, while the prospective leading term on differentiating is \ensuremath{w^{m+n-1}}(mPR\ensuremath{\prime}-nP\ensuremath{\prime}R). As in the chain-rule calculation of [J, \S{}3 and Proposition 4.1], as long as m+n>1-u, mPR\ensuremath{\prime}-nP\ensuremath{\prime}R=0. For m>0 and deg P>0 this implies n/m=deg R/deg P, with the same ratio of multiplicities at every zero of P. The leading exponents m,n vary continuously along a Puiseux path: between splits they are piecewise linear, given by the leading exponent of the polynomial after substitution of the truncation, and match at an endpoint by the Newton polygon rule. The possible ratios of degrees in \ensuremath{\eta} form a finite set (both are bounded by the y-degrees of the polynomials). At the initial x-side group the ratio is \ensuremath{\beta}/\ensuremath{\alpha}. Hence the ratio stays \ensuremath{\beta}/\ensuremath{\alpha} on any continued interval while the inequality is strict. Equality with m>0 cannot occur at u\ensuremath{\ge}1, because then m+n=(1+\ensuremath{\beta}/\ensuremath{\alpha})m>0\ensuremath{\ge}1-u; at u<1 it is excluded by the no-pole assertion and the pole-vertex characterization (A3,A4). Thus n/m=\ensuremath{\beta}/\ensuremath{\alpha} until m=0. Integrating the displayed logarithmic derivative, or comparing multiplicities at each zero, shows every root multiplicity of P is divisible by \ensuremath{\alpha}. Since no split occurs through height 1, the exponent m falls from k to k-l, by slope -l. The common truncation until this height has integral exponents: monodromy fixes the single x-side group and its common coefficients. This gives D=1. \ensuremath{\square} \subsection*{5.2. Exact terminal condition and local Jacobian test} 

For a representative group of size j at height h\ensuremath{\ge}1 with m>0 and minimal truncation denominator D, put U\ensuremath{_{0}}=h+m/j. If there is no further split before m=0 then the stop is at U=U\ensuremath{_{0}}. Put e=denom(DU), N=De. By monodromy of the truncation and of the new coefficient, the j simple nonzero roots at the stop form orbits of length e. Indeed the stabilizer of the truncation acts on this coefficient by a primitive e-th root of unity, and nonzero coefficients have orbit length e. The generic simple-root condition means no further fractional choice is needed to continue such a root: the formal implicit function theorem in t=\ensuremath{w^{-1/N}} applies. Thus e|j and there are j/e points represented by this group up to monodromy, each with pole order N of w and index \ensuremath{\mu}=N(U-1). Their total contribution to \ensuremath{r_{x}} is (j/e)(\ensuremath{\mu}-1), with 2\ensuremath{\le}\ensuremath{\mu}\ensuremath{\le}d. The denominator is minimal because the truncation and nonzero coefficient together have least denominator N. 

\textbf{Lemma 5.2 (integral truncation).} If D=1 and N>1 at such a stop, then \ensuremath{\mu}\ensuremath{\ge}N+(\ensuremath{\mu} mod N)\ensuremath{\ge}N+1. 

\textit{Proof.} By minimality N=denom(U), gcd(\ensuremath{\mu},N)=1. In the chart w=\ensuremath{t^{-N}}, y=\ensuremath{\phi}(t)+\ensuremath{\eta}\ensuremath{t^{NU}}, the substituted f,g are holomorphic in (t,\ensuremath{\eta}) at t=0, since m=n=0. Here \ensuremath{\phi}(t) is invariant under t\ensuremath{\to}\ensuremath{\zeta}t for \ensuremath{\zeta} a primitive N-th root of unity. The substituted polynomials are invariant under (t,\ensuremath{\eta})\ensuremath{\to}(\ensuremath{\zeta}t,\ensuremath{\zeta}\ensuremath{^{\text{-\ensuremath{\mu}}}}\ensuremath{\eta}). Their t-derivatives at \ensuremath{\eta}=0 have order at least N-1, and their \ensuremath{\eta}-derivatives there have order at least r=\ensuremath{\mu} mod N (the corresponding power series contain only powers congruent to r). Since 1\ensuremath{\le}r<N, the Jacobian determinant at \ensuremath{\eta}=0 has order at least N-1+r. But the coordinate change gives the exact determinant -cN t\ensuremath{^{\text{\ensuremath{\mu}-1}}}. Hence \ensuremath{\mu}-1\ensuremath{\ge}N-1+r, as asserted. No analogous inequality for fractional truncations is used. \ensuremath{\square} \subsection*{5.3. Complete finite recursion for a lower bound} 

If a true split occurs before the stop, let its height be u\ensuremath{\in}(h,U\ensuremath{_{0}}), with \ensuremath{\nu}=denom(Du). The new m is m\ensuremath{\prime}=m-j(u-h)>0. The stabilizer of the preceding truncation permutes the nonzero roots of its leading polynomial in orbits of length \ensuremath{\nu}. If \ensuremath{\nu}=1, use any partition j=\ensuremath{\sum}\ensuremath{j_{r}} with at least two parts, each a positive multiple of \ensuremath{\alpha}, and give all children denominator D. If \ensuremath{\nu}>1, use j=j\ensuremath{_{0}}+\ensuremath{\nu}\ensuremath{\sum}\ensuremath{j_{r}}, \ensuremath{j_{r}}\ensuremath{\in}\ensuremath{\alpha}\ensuremath{\mathbb{Z}}\ensuremath{_{\text{>0}}}, j\ensuremath{_{0}}\ensuremath{\in}\ensuremath{\alpha}\ensuremath{\mathbb{Z}}\ensuremath{_{\text{\ensuremath{\ge}0}}}. 

The zero child, when present, has denominator D, and each representative nonzero child has denominator D\ensuremath{\nu}. In either case every child has size strictly smaller than j, and its new height and m are u,m\ensuremath{\prime}. Common coefficients between true splits cannot enlarge the denominator: the stabilizer of the group fixes each of them. The denominator increases exactly when a nonzero new coefficient breaks that stabilizer. This also proves that all possible next split heights are represented by the stated \ensuremath{\nu}. 

Care is required about costs. A representative group has D conjugate copies; a nonzero child orbit contributes a single representative group with D\ensuremath{\nu} copies. At a stop, summing j/e copies of order N gives Dj, the total number of roots represented by that group and all its conjugates. At a split, the identity Dj=Dj\ensuremath{_{0}}+\ensuremath{\sum}D\ensuremath{\nu}\ensuremath{j_{r}} preserves this count. Thus one adds the costs of the representatives \textit{without} multiplying each nonzero child cost by \ensuremath{\nu} a second time. The initial D=1 state counts precisely the x-side points contributing to \ensuremath{r_{x}}. 

\textbf{Lemma 5.3 (finiteness and soundness).} Set \ensuremath{N_{max}}=\ensuremath{\lfloor}d l/(k-l)\ensuremath{\rfloor}. Every feasible state satisfies D\ensuremath{\le}\ensuremath{N_{max}} and D(U\ensuremath{_{0}}-1)\ensuremath{\le}d. Every descendant stop is at height at least U\ensuremath{_{0}}, since subsequent slopes in m have magnitude at most j, and its denominator is a multiple of D. The inequalities follow from \ensuremath{\mu}\ensuremath{\le}d and (A11), which also gives N\ensuremath{\le}\ensuremath{N_{max}}. Therefore a true split must have 1\ensuremath{\le}\ensuremath{\nu}\ensuremath{\le}min(j/\ensuremath{\alpha},\ensuremath{\lfloor}\ensuremath{N_{max}}/D\ensuremath{\rfloor}); for each such \ensuremath{\nu} it suffices to enumerate integers n with h<n/(D\ensuremath{\nu})<U\ensuremath{_{0}} and denom(Du)=\ensuremath{\nu}. Nonzero children exist at every true split. This is a derived bound covering every actual next split. 

Define C(j,D,h,m) to be the minimum cost of a stop satisfying \S{}5.2 or a split satisfying the preceding conditions, adding the recursively computed child costs. If no option is allowed, set C=+\ensuremath{\infty}. Enumerating the integer partitions additively gives precisely the minimum because costs are additive and depend only on the state, not the orbit labels. The strict decrease of j along a split means this recursion terminates; the bound on heights and denominators makes each stage finite. Induction on j proves that each real tree has cost at least C. It is permissible that some of the enumerated trees are not realizable; the computed value is a lower bound. \ensuremath{\square} 

Executing the exact recursion in \texttt{unified\_xside.py} at (l,1,1,k-l) gives the values of Table 3, with 1915, 3241 and 6980 memoized states respectively. For example for (70,42), the minimizing relaxed witness splits first at u=3/2 into a representative nonzero group of size 8 (denominator 2) and zero group of size 26. The former splits into sizes 6 and 2 at u=2, stopping at U=5/2 and 7/2 with indices 3 and 5 and total cost 20. The latter splits at u=5/3 into a representative nonzero group of size 8 (denominator 3) and a zero group of size 2 (denominator 1), stopping at U=2 and 3 with indices 3 and 2 and total cost 18. Cost 38 is achieved in the relaxed recursion, and no smaller value occurs by exhaustion of all bounded choices. The other witnesses are in the raw certificate. Since r\ensuremath{_{\text{\ensuremath{\infty}}}}=6, Table 3 proves p\ensuremath{\ge}13 for these three pairs, while all remaining W pairs have p\ensuremath{\ge}10. Hence W satisfies p\ensuremath{\ge}10 in every case. \section*{6. Separation at every pole vertex (Jaswal's (6.1))} 

For any surviving pole vertex G, \ensuremath{z_{G}}>1 (Table 1), whereas the terminal split has z<1. Thus G has a preceding true split on its path to the base. Let F be that split, q the multiplicity of G's direction, and abbreviate K=\ensuremath{K_{F}}, \ensuremath{\nu}=\ensuremath{\nu}\ensuremath{_{\text{F}}}, \ensuremath{\gamma}=\ensuremath{\gamma}\ensuremath{_{\text{F}}}, \ensuremath{\rho}=\ensuremath{\gamma}/K. All arguments below concern this immediate edge, not a distant ancestor. \subsection*{6.1. General cases} 

By (A12), V=\ensuremath{\nu}\ensuremath{_{\text{G}}}K/\ensuremath{\varepsilon}-\ensuremath{K_{G}}>0. If \ensuremath{\varepsilon}=1, V is a positive integer and so V\ensuremath{\ge}t=1 for all records except B\ensuremath{\prime}. For B\ensuremath{\prime}, V=3K-10>0 implies K\ensuremath{\ge}4 and V\ensuremath{\ge}2=t. This covers all nonzero attachments, including those following arbitrarily many arms. 

If F is unary and G is on its zero direction, \ensuremath{\varepsilon}=\ensuremath{\nu}\ensuremath{\ge}2. There must be at least one nonzero side orbit, hence \ensuremath{\rho}>1 and q>\ensuremath{\rho} (q\ensuremath{\ge}2). Since q|s, q\ensuremath{\le}s. From (A8,A12), \ensuremath{\rho}=q[1-\ensuremath{\nu}\ensuremath{_{\text{G}}}\ensuremath{z_{G}}/(\ensuremath{K_{G}}+V)], \ensuremath{\nu}\ensuremath{_{\text{G}}}\ensuremath{z_{G}}=t(\ensuremath{\alpha}+\ensuremath{\beta}-1/s). It follows that V>t[(\ensuremath{\alpha}+\ensuremath{\beta})-q/s]/(q-1)\ensuremath{\ge}t(\ensuremath{\alpha}+\ensuremath{\beta}-1)/(s-1)\ensuremath{\ge}t, because s\ensuremath{\le}\ensuremath{\alpha}+\ensuremath{\beta} for all singleton records in Table 1, and also for B\ensuremath{\prime}, B and D if they arise as an arm. If s=1 the hypothesized q\ensuremath{\ge}2 is impossible. This deals with arm attachment and all singleton shapes. It remains to treat a direct zero attachment at a merge. Argue by contradiction assuming V<t. The same formula gives \ensuremath{\rho}<q(1+1/s)/(\ensuremath{\alpha}+\ensuremath{\beta}+1)\ensuremath{\le}(s+1)/(\ensuremath{\alpha}+\ensuremath{\beta}+1)<1 for all vertices in multi-vertex shapes. There are then no side roots. Every other descending direction is nonzero. If such a direction has multiplicity q\ensuremath{_{r}}\ensuremath{\ge}q and state z\ensuremath{_{r}}, then z\ensuremath{_{r}}=K-\ensuremath{\gamma}/q\ensuremath{_{r}}\ensuremath{\ge}K-\ensuremath{\gamma}/q=\ensuremath{\nu} \ensuremath{z_{G}}, with equality when q\ensuremath{_{r}}=q. We will exclude V<t using just these facts and the possibilities for the other child subtrees. \subsection*{6.2. Arm and subtree lemmas (unbounded)} 

Every pole seed has J\ensuremath{\ge}2. By (A9), i\ensuremath{\ge}J for every child, and a nonempty unary arm at least doubles J. In particular if i=2, each child with only one pole must be the pole itself and have J=2; a nonempty arm cannot qualify. A root of any subtree with J\ensuremath{\le}4 has only the possibilities proved next. 

\textbf{One-pole arms with M=1.} For a child M=1, q=1. The unary assertion (A6) gives M=1 also at its parent, a=\ensuremath{\nu}\ensuremath{\ge}2, \ensuremath{\varepsilon}=1 and b=1+E\ensuremath{\nu}. The edge formula and integrality of K give \ensuremath{z_{F}}=Ez\ensuremath{_{\text{G}}}/(1+(E-1)\ensuremath{\nu}), 1+(E-1)\ensuremath{\nu} divides \ensuremath{z_{G}} when \ensuremath{z_{G}} is integral. Indeed 1+E\ensuremath{\nu} is relatively prime to 1+(E-1)\ensuremath{\nu}. Thus arms from A,F,L retain z=2, arms from C,E have z\ensuremath{\in}\{2,3\}, from A\ensuremath{_{0}} have z\ensuremath{\in}\{2,4\}. Arms from A have even j (at every step j multiplies by \ensuremath{\nu}). These conclusions include the seed as the empty arm. 

\textbf{A+A subtree.} At the first merge both arm states have M=1, q=1, z=2; therefore their \ensuremath{\varepsilon} values must be equal, and both are nonzero as at most one zero orbit exists. Descending q=1 forces \ensuremath{\rho}<1, so no side roots. Here i\ensuremath{\ge}2. If \ensuremath{\nu}=1, a=2, b>2 and b is odd by (A10). Then M=1 and J=2i\ensuremath{\ge}4, with J\ensuremath{\le}4 forcing i=2. The edge equation gives K=2b/(b-2), whence b-2 divides 4 and b odd implies b=3, K=6, z=4. If \ensuremath{\nu}>1, a=2\ensuremath{\nu}, gcd(\ensuremath{\nu},b)=1, M\ensuremath{\le}2 and J\ensuremath{\ge}i\ensuremath{\nu}\ensuremath{\ge}4. Equality would require \ensuremath{\nu}=2,i=2,M=2, but b odd makes this impossible. Above the merge J doubles on each unary edge. Thus J\ensuremath{\ge}4 for this subtree and J\ensuremath{\le}4 is possible only for the immediate merge (z,j,M)=(4,4,1). 

\textbf{B arm with J\ensuremath{\le}4.} There is at most one unary edge above the leaf, or else J\ensuremath{\ge}8. For one edge, q=1 would give i=4, a=\ensuremath{\nu}\ensuremath{\ge}2 and M=1 by (A6), so J\ensuremath{\ge}8. Otherwise q=2, i=2, a/M=2; write b/M=b\ensuremath{_{0}}, an odd integer \ensuremath{\ge}3 because q>a/b and gcd(a/M,b/M)=1. The formula gives \ensuremath{z_{F}}=(\ensuremath{\varepsilon}/\ensuremath{\nu})(3/2)(1-1/b)/(1-1/b\ensuremath{_{0}})<9/4. The same bound holds at the B seed, whose z is 3/2. 

\textbf{B+B subtree has J>2.} If J\ensuremath{\le}2 at its merge then i=2, a=M, both children direct B with q=2. Equal z and q force both edge factors to be one (both orbits nonzero if $\nu>1$), no side roots since a/b\ensuremath{\le}1. If \ensuremath{\nu}>1, a=4\ensuremath{\nu} cannot divide b\ensuremath{\equiv}1 mod \ensuremath{\nu}; if \ensuremath{\nu}=1, a=4 divides b and the two roots of multiplicity 2 violate (A10). Unary edges above only increase J. 

\textbf{A+B subtree has J>2, and if J\ensuremath{\le}4 then z<3.} At the merge, i\ensuremath{\le}4 and the A child has M=1, q=1, j=i even. If i=2 then both children are direct, \ensuremath{q_{A}}=1, \ensuremath{q_{B}}=2. Both nonzero is impossible (2=\ensuremath{z_{A}}>\ensuremath{z_{B}}=3/2 though \ensuremath{q_{A}}<\ensuremath{q_{B}}). A zero is impossible by monotonicity of K-\ensuremath{\gamma}/q. Thus B zero, K-\ensuremath{\gamma}=2 and K-\ensuremath{\gamma}/2=3\ensuremath{\nu}/2 imply K=3\ensuremath{\nu}-2, \ensuremath{\gamma}=3\ensuremath{\nu}-4, z<K/\ensuremath{\nu}<3. If J=2, a=M and \ensuremath{\rho} is reciprocal of an integer. For \ensuremath{\nu}>2, 1/2<\ensuremath{\rho}<1 prohibits this. For \ensuremath{\nu}=2, \ensuremath{\rho}=1/2 and a=4 (no sides), b=8 contradicts b\ensuremath{\equiv}1 mod 2. 

If i=4 and J\ensuremath{\le}4, then a=M, \ensuremath{\rho}=1/b\ensuremath{_{0}} with b\ensuremath{_{0}}\ensuremath{\ge}2 because \ensuremath{q_{A}}=1. A zero is impossible since the B child has J\ensuremath{\le}4 and z<9/4, while \ensuremath{\nu}\ensuremath{z_{A}}\ensuremath{\ge}4. Thus A nonzero and K=2b\ensuremath{_{0}}/(b\ensuremath{_{0}}-1)\ensuremath{\le}4. If \ensuremath{\nu}\ensuremath{\ge}2, z<2 or equals the weaker bound 2; if \ensuremath{\nu}=1 and b\ensuremath{_{0}}\ensuremath{\ge}3, z<3. The only remaining case \ensuremath{\nu}=1,b\ensuremath{_{0}}=2 gives K=4, \ensuremath{\gamma}=2. If \ensuremath{q_{B}}\ensuremath{\ge}2 then \ensuremath{z_{B}}\ensuremath{\ge}3, contradiction; if \ensuremath{q_{B}}=1 there are two roots of multiplicity 1, a=2,b=4, contrary to (A10). This completes the merge proof; since J>2, any unary edge above it gives J>4. \subsection*{6.3. Exhaustive merge analysis} 

The following case analysis concerns only the possibly failing \textit{direct zero} attachment of a pole G. All sibling subtrees are treated using the lemmas above. There are at most three vertices in total; hence the sibling structure is either an arm, two arms, or one subtree containing the other two vertices. Every possibility is covered. 

\textbf{d=9: A\ensuremath{_{0}}+A.} Both q=1; the only chance of a zero attachment is A with the other arm z=4, so \ensuremath{\nu}=2. Then V=K-5 is a positive integer. A\ensuremath{_{0}} as zero would require a sibling z\ensuremath{\ge}8. For A+A+A, equal z=2 along the arms rules out zero at a direct three-way merge or at the inner merge. At the outer merge a direct zero A of q=1 has i=2, but the sibling A+A subtree requires i\ensuremath{\ge}J\ensuremath{\ge}4. A pole attached via an arm was already covered. This proves (6.1) in all degree-nine cases. 

\textbf{d=10: E+F, C+C, L+L.} Both q=1, and the arm z values are in \{2,3\}. Their ratio cannot be an integer \ensuremath{\ge}2, ruling out zero. The other singleton shapes are covered by \S{}6.1. 

\textbf{A\ensuremath{_{0}}+B.} If A\ensuremath{_{0}} zero, i=2 forces direct B (q=2, z=3/2), contradicting \ensuremath{z_{B}}\ensuremath{\ge}4\ensuremath{\nu}. If B zero with q=1, i=4, the A\ensuremath{_{0}}-arm has q=1 and z=2 or 4; neither equals 3\ensuremath{\nu}/2 for integral \ensuremath{\nu}\ensuremath{\ge}2. If B zero with q=2, i=2 forces A\ensuremath{_{0}} direct. K-\ensuremath{\gamma}=4 and K-\ensuremath{\gamma}/2=3\ensuremath{\nu}/2 give K=3\ensuremath{\nu}-4 and V=4-12/\ensuremath{\nu}. Positivity gives \ensuremath{\nu}\ensuremath{\ge}4 and V\ensuremath{\ge}1. 

\textbf{A+A+B.} If A zero, i=2, a sibling A+B subtree is impossible (J>2). With two sibling arms both must be direct, including B of q=2,z=3/2, contradicting 2\ensuremath{\nu}\ensuremath{\le}\ensuremath{z_{B}}. If B zero with q=2, i=2, A+A subtree is impossible; two direct A siblings give K-\ensuremath{\gamma}=2 and K-\ensuremath{\gamma}/2=3\ensuremath{\nu}/2, hence K=3\ensuremath{\nu}-2 and V=4-6/\ensuremath{\nu}\ensuremath{\ge}1. If B zero with q=1, i=4, an A-arm has q=1,z=2 and cannot match 3\ensuremath{\nu}/2. A sibling A+A subtree must have J\ensuremath{\le}4, hence (z,j,M)=(4,4,1) with q=1; again 4\ensuremath{\ne}3\ensuremath{\nu}/2. 

\textbf{d=11: A+B\ensuremath{\prime}.} If A zero, i=2 forces B\ensuremath{\prime} direct q=2,z=3, contradicting z\ensuremath{\ge}2\ensuremath{\nu}. If B\ensuremath{\prime} zero with q=1, the A-arm cannot match 3\ensuremath{\nu}. For q=2, i=2 forces A direct: K-\ensuremath{\gamma}=2 and K-\ensuremath{\gamma}/2=3\ensuremath{\nu} imply K=6\ensuremath{\nu}-2 and V=8-6/\ensuremath{\nu}\ensuremath{\ge}5>2=t. 

\textbf{A+B+B.} If A zero, i=2 precludes B+B subtree; two direct B siblings have q=2,z=3/2<2\ensuremath{\nu}. If B zero with q=2, i=2 precludes A+B subtree; in the three-way merge the other direct B has q=2 and z=3/2, contradicting z=3\ensuremath{\nu}/2. If B zero with q=1, i=4, the other children are A- or B-arms with J\ensuremath{\le}4, or an A+B subtree with J\ensuremath{\le}4. Every such child has z<3, whereas q\ensuremath{_{r}}\ensuremath{\ge}1 implies z\ensuremath{_{r}}\ensuremath{\ge}3\ensuremath{\nu}/2\ensuremath{\ge}3. 

\textbf{C+D.} If C zero, i=2 forces D direct (q=3,z=4/3), contradicting z\ensuremath{\ge}3\ensuremath{\nu}. If D zero with q=1, its C-arm sibling has q=1 and z\ensuremath{\in}\{2,3\}; neither equals 4\ensuremath{\nu}/3 for integral \ensuremath{\nu}\ensuremath{\ge}2. If q=3, i=2 forces C direct. K-\ensuremath{\gamma}=3, K-\ensuremath{\gamma}/3=4\ensuremath{\nu}/3 yield 2K=4\ensuremath{\nu}-3, impossible by parity. 

We have treated both branch and merge attachments to each pole vertex and used no bound on the lengths or parameters of intervening arms. Therefore (6.1) holds at every pole vertex for all admissible d=9,10,11 shapes. This establishes the hypothesis of (A13). \section*{7. Genus upper bounds and composition} 

Put h=deg\ensuremath{_{\text{\ensuremath{\Gamma}}}}H. By (A12\ensuremath{\prime},A13), 1\ensuremath{\le}h\ensuremath{\le}\ensuremath{\sum}\ensuremath{\lfloor}o/\ensuremath{\beta}\ensuremath{\rfloor}, with caps shown in Table 2. The induced map (H,g) to $\mathbb{P}^{1}$\ensuremath{\times}$\mathbb{P}^{1}$ has generic degree e=[\ensuremath{\mathbb{C}}(\ensuremath{\Gamma}):\ensuremath{\mathbb{C}}(H,g)], dividing both d and h. In the birational case it identifies \ensuremath{\Gamma} with the normalization of an integral curve having projection degrees h,d and arithmetic genus (h-1)(d-1). The order of the two bidegrees is immaterial to this formula. 

\textbf{Proposition 7.1.} In the birational case, p\ensuremath{\le}(d-1)(h-1)-\ensuremath{\beta}h(h-1)/2. \textit{Proof.} At every H-pole, g has a pole of order at least \ensuremath{\beta} times its H-pole order. In local surface coordinates u=1/H, v=1/g at (\ensuremath{\infty},\ensuremath{\infty}), every branch over that point therefore has ord(v)\ensuremath{\ge}\ensuremath{\beta} ord(u). Their orders of u sum to h; conversely every branch at (\ensuremath{\infty},\ensuremath{\infty}) is such a branch. Blow up successively using coordinates (u,v/u), \ldots{}, (u,v/u\ensuremath{^{\text{\ensuremath{\beta}-1}}}). At each of the \ensuremath{\beta} centers, including the original point, every branch passes through the center and has multiplicity ord(u), since ord(v/\ensuremath{u^{j}})\ensuremath{\ge}ord(u) for j=0,\ldots{},\ensuremath{\beta}-1. The multiplicity of the strict transform curve at that center is their sum h. For an integral curve on a smooth surface, blowing up a point of multiplicity m reduces arithmetic genus by m(m-1)/2; this follows from adjunction and the intersection formulas for the exceptional divisor. Normalizing any remaining singularities only decreases arithmetic genus further. Thus the total genus drop is at least \ensuremath{\beta}h(h-1)/2, giving the claimed inequality. If h=1, \ensuremath{\Gamma} is rational directly. \ensuremath{\square}         
\begin{center}\begin{minipage}{\textwidth}\centering\small Table 4. Maximum birational genus bound for the relevant h and \ensuremath{\beta}.

\begin{tabular}{p{.17\textwidth}p{.17\textwidth}p{.17\textwidth}p{.17\textwidth}p{.17\textwidth}}
\hline
d & \ensuremath{\beta} & h=1 & h=2 & h=3 \\
\hline
9 & 3 & 0 & 5 & 7 \\
\hline
9 & 4 & 0 & 4 & --- \\
\hline
10 & 3 & 0 & 6 & 9 \\
\hline
10 & 4 & 0 & 5 & --- \\
\hline
10 & 5 & 0 & 4 & --- \\
\hline
11 & 3 & 0 & 7 & 11 \\
\hline
11 & 5 & 0 & 5 & --- \\
\hline
\end{tabular}\end{minipage}\end{center}

In every row of Table 2 with h capped at 1, p>0 excludes the shape. For the other rows, Table 4 is strictly below the lower bounds in Table 2, using p\ensuremath{\ge}10 from \S{}5 for W. This already excludes all birational maps (H,g). For d=11, prime d and 1\ensuremath{\le}h\ensuremath{\le}3 force e=1. For d=9, h=2 forces e=1; for d=10, h=3 forces e=1. The only nonbirational possibilities are d=9 with h=e=3 and d=10 with h=e=2. In either case degree multiplicativity gives \ensuremath{\mathbb{C}}(H,g)=\ensuremath{\mathbb{C}}(H), so g=\ensuremath{G_{A}}(H) with degree d/h. We must still exclude these possibilities; it would be incorrect to apply the birational genus formula to them. \subsection*{7.1. Degree nine, h=3} 

Only X, A\ensuremath{_{0}}+A and A+A+A have cap 3. Their g-pole orders are (3,3,3); because \ensuremath{\beta}=3, H has a simple pole at each, with no other poles. If g=\ensuremath{G_{A}}(H), infinity is a pole of \ensuremath{G_{A}} of order 3. The degree of \ensuremath{G_{A}} is 3, so it is a polynomial. Each such H-pole attains t=1, and the composition obstruction (A14,A16--A18) applies. More explicitly, on every general fiber the birational option has been excluded by the genus inequality, so the factorization holds on all general fibers under consideration. The arc condition is available on every fiber, not just the chosen general one, by (A14). This is precisely the hypothesis for the obstruction. \subsection*{7.2. Degree ten, h=2} 

The rational function \ensuremath{G_{A}} would have degree 5. The order of a pullback pole at a point is the pole order downstairs multiplied by that point's ramification index for H. A fiber of the degree-two function H has total ramification multiplicity 2. Analyze the pole partition: 
\begin{itemize}
 
\item \textbf{(3,3,3,1).} Because \ensuremath{\beta}=3, h=2 uses two simple H-poles among the three order-3 poles of g. Infinity is an order-3 pole of \ensuremath{G_{A}}. The remaining g-poles of orders 3 and 1 cannot be partitioned into degree-two fibers over finite poles: a two-point fiber has equal orders, whereas a singleton fiber has even order. Thus no composition. 
\item \textbf{(4,4,2).} Here \ensuremath{\beta}=4, both order-4 poles are simple H-poles. Infinity has order 4 for \ensuremath{G_{A}}; the remaining order-2 pole comes from its unique finite simple pole and is ramified for H. (It cannot be an additional H-pole.) This fits the one finite simple pole hypothesis. 
\item \textbf{(5,5).} Here \ensuremath{\beta}=5, both poles are simple H-poles, and infinity is an order-5 pole of \ensuremath{G_{A}}. Thus \ensuremath{G_{A}} is a polynomial. 
\end{itemize}

In the latter two cases every degree-ten vertex has t=1, and at a simple H-pole the order t is attained. By (A14) the arc condition holds on every fiber. The birational and degree-one cases have already been excluded for every general fiber; if any fiber allowed the birational alternative it would contradict the same uniform bounds, so on general fibers the only possible factorization has degree 5 and at most one finite pole, which must be simple if present. The assumed obstruction (A16--A18) gives a contradiction. This also disposes of every remaining degree-ten case. 

\textbf{Proof of Theorem 1.1.} The pole-shapes are exhaustive under (A1--A7) and Lemma 3.2. The finite necessary-model enumeration, with the independent W refinement, gives uniform lower genus bounds. Section 6 proves (6.1) on every pole path without any search cutoff. Consequently (A13) gives the stated H caps. Section 7 eliminates both birational and nonbirational images for all three values of d. All uses of imported results are conditional on \S{}2. \ensuremath{\square} 
\section*{8. Extensions to geometric degrees 12, 13 and 14}
\textit{Review status.} This section integrates the subsequent case reductions and exact computations. It is a working extension of Theorem 1.1. The exclusions in this section require the local arguments identified below, in addition to (A1)--(A19). The degree-12 and degree-13 local separation arguments are incorporated below; additional degree-14 arguments are supplied in the text and accompanying proof notes. None of these extensions has been independently refereed. In particular, the numerical contradictions in the birational case must not be interpreted as contradictions in every intermediate-field case.

\subsection*{8.1. A common obstruction at a split}
Let $q_r$ be the multiplicities of the distinct roots of $\chi$ (each conjugate counted separately). By (A2), with $\rho=a/b$, we have
\[
  Q'-\frac{b}{a}\frac{\chi'}{\chi}Q=C,\qquad C\ne0.
\]
\textbf{Lemma 8.1.} It is not possible that $(b/a)q_r$ is integral for every $r$. In particular, $M=\gcd(a,b)<a$ and $J=j/M\ge 2i$.

\textit{Proof.} Suppose all $m_r=(b/a)q_r$ are integers. They are positive, and the split restrictions exclude $m_r=1$. The polynomial $U=\prod_r(\eta-\zeta_r)^{m_r}$ has degree $b$ and logarithmic derivative $(b/a)\chi'/\chi$. Thus $(Q/U)'=C/U$. At each distinct root of $\chi$, $Q$ has a simple zero, so the total pole order of $Q/U$ is $\sum_r(m_r-1)=b-\#\{r\}\le b-2$. On the other hand, expansion at infinity gives
\[
 Q/U=c_0+c_1\eta^{1-b}+O(\eta^{-b}),\qquad c_1\ne0.
\]
The nonconstant rational function $Q/U-c_0$ has a zero of order $b-1$ at infinity, exceeding its total pole order. This is impossible. If $a\mid b$ then all $m_r$ are integral, so $M<a$. Since $M$ divides $a$, $j/M=ia/M\ge2i$. \hfill$\square$

This lemma is also obtained in [A, Lemma 3], by cancellation of a polynomial solution. We cite that overlapping result explicitly. It applies to actual split polynomials and is an additional necessary arithmetic filter; it is not an assumption of realizability of a numerical tree.

\subsection*{8.2. Unified relaxed enumeration and genus comparison}
For every pole tuple $(\alpha,\beta,t,s,\nu)$ use the weight $ts\alpha\beta/\nu$. All pole shapes have common $\alpha,\beta$, total weight $d$, and the conditions in Lemma 3.3. In the extension the independent relaxed enumerator records for each subtree $(\Delta,j,M,K_*,\nu_*)$, where the last two coordinates describe a pole leaf when present and are zero otherwise. At a new parent put $E=(b-1)/\nu$. The child records satisfy
\[
 i\mid j_r,\quad q_r=j_r/i\mid M_r,\quad
 Kj_r=i\gamma+\varepsilon_r\Delta_r,\quad
 \Delta=i\gamma E>\sum_r\Delta_r.
\]
The algorithm tries every partition into proper nonempty submultisets and every successive unary transition. For a nonzero descending orbit the displayed edge relation determines $K$. A zero descending orbit, when another orbit is present, determines $\nu$ from the same identity. If all descending orbits are nonzero, a possible zero side root of multiplicity $h_0$ gives $\nu\mid\gamma-Kh_0$; here $0\le h_0\le\lfloor(\gamma-1)/K\rfloor$. When the only descending orbit is zero, the side-orbit multiplicity sum $S$ is positive, and $\gamma(Eq-S)=zq(q+\nu S)$ bounds $\nu<\gamma E/z$. These are finite choices under $\Delta<150$; the bound on $\nu$ is derived, not an arbitrary search cutoff.

For $\nu>1$, $Q\in\eta\mathbb C[\eta^\nu]$ gives at most $E$ nonzero orbits. The remaining multiplicities are allowed to range over a relaxation bounded by the available number of side orbits and their maximum multiplicity $\lfloor(\gamma-1)/K\rfloor$. In particular, the possible multiplicities of a zero side root include every lift of the residue modulo $\nu$, rather than just its least nonnegative representative. The code imposes $\gcd(K,\nu)=1$, Lemma 8.1, the positivity of the last height difference into each pole, and the trunk constraint when appropriate. At the terminal it tests $K<\nu$ or $K=\nu=1$, $k=j$, $l=j-\Delta>0$, $\alpha\mid k,l$, and (A19). Terminals are tested before representative states are deduplicated. All geometric candidates must occur in this relaxation assuming the imported edge and trunk rules.

For the elementary $x$-side lower bound, write
\[
 c(N)=\max\{2,\lceil N(k-l)/l\rceil\}-1,
 \quad B(0)=0,\quad B(m)=\min_{1\le N\le m}\{B(m-N)+c(N)\}.
\]
By (A11), $r_x\ge B(l)$. With $r_\infty=d-\#\{g\text{-poles}\}$ the resulting lower bound is
\[
 p\ge 1-d+\left\lceil(r_\infty+B(l))/2\right\rceil.
\]
For $\Delta\ge150$ use $r_x\ge\lceil\Delta/2\rceil\ge75$ instead, so the enumeration accounts for the infinite tail as well. With $h=\deg_\Gamma H\le d/\beta$ and $e=[\mathbb C(\Gamma):\mathbb C(H,g)]$, we have $e\mid\gcd(d,h)$. In the birational case the proof of Proposition 7.1 yields
\[
 p\le U(d,h,\beta):=(d-1)(h-1)-\beta h(h-1)/2.
\]
For integral $1\le h\le\lfloor d/\beta\rfloor$ this is nondecreasing, since $U(d,h+1,\beta)-U(d,h,\beta)=d-1-\beta h\ge0$ within the range of consecutive permissible $h$. We can use the largest allowed $h$ even when the actual degree is unknown. This comparison is conditional on the pole estimate for $H$; we discuss its local verification separately.

\begin{center}\small
Table 5. Degree 12: relaxed terminal-pair counts and genus bounds.
\begin{tabular}{p{.49\textwidth}rrrr}
\hline Pole tuples & Count & Lower & Upper & $r_\infty$ \\ \hline
(2,3,1,1,1); (2,3,1,1,1) & 0 & 31 & 15 & 8 \\
(2,3,1,1,1); (2,3,1,1,2); (2,3,1,1,2) & 0 & 31 & 15 & 8 \\
(2,3,1,1,2); (2,3,1,1,2); (2,3,1,1,2); (2,3,1,1,2) & 2 & 23 & 15 & 8 \\
(2,3,1,1,2); (2,3,1,3,2) & 1 & 31 & 15 & 8 \\
(2,3,1,1,2); (2,3,3,1,2) & 1 & 26 & 15 & 10 \\
(2,3,1,2,1) & 3 & 18 & 15 & 8 \\
(2,3,1,2,3); (2,3,1,2,3); (2,3,1,2,3) & 20 & 17 & 15 & 6 \\
(2,3,1,2,3); (2,3,2,2,3) & 0 & 31 & 15 & 8 \\
(2,5,1,3,5); (2,5,1,3,5) & 31 & 7 & 6 & 8 \\
(2,5,2,3,5) & 5 & 1 & 6 & 10 \\
(2,9,1,2,3) & 6 & 13 & 0 & 10 \\
(2,11,1,6,11) & 112 & 3 & 0 & 10 \\
(3,4,1,1,2); (3,4,1,1,2) & 0 & 31 & 10 & 8 \\
(3,4,1,1,3); (3,4,1,1,3); (3,4,1,1,3) & 0 & 31 & 10 & 9 \\
(3,4,1,1,3); (3,4,2,1,3) & 0 & 32 & 10 & 10 \\
(3,5,1,2,5); (3,5,1,2,5) & 5 & 8 & 6 & 8 \\
(3,5,2,2,5) & 2 & 18 & 6 & 10 \\
(3,10,1,2,5) & 3 & 14 & 0 & 10 \\
(3,11,1,4,11) & 62 & 3 & 0 & 10 \\
(4,11,1,3,11) & 3 & 28 & 0 & 10 \\
(5,6,1,1,5); (5,6,1,1,5) & 0 & 32 & 5 & 10 \\
(6,11,1,2,11) & 2 & 15 & 0 & 10 \\
\hline
\end{tabular}\end{center}
\begin{center}\small
Table 6. Degree 13: relaxed terminal-pair counts and genus bounds.
\begin{tabular}{p{.49\textwidth}rrrr}
\hline Pole tuples & Count & Lower & Upper & $r_\infty$ \\ \hline
(2,3,1,1,1); (2,3,1,1,2); (2,3,1,2,3) & 0 & 30 & 18 & 8 \\
(2,3,1,1,2); (2,3,1,1,2); (2,3,1,1,2); (2,3,1,2,3) & 0 & 30 & 18 & 8 \\
(2,3,1,1,2); (2,3,1,5,3) & 3 & 27 & 18 & 8 \\
(2,3,1,2,3); (2,3,1,3,2) & 14 & 17 & 18 & 8 \\
(2,3,1,2,3); (2,3,3,1,2) & 0 & 31 & 18 & 10 \\
(3,4,1,1,3); (3,4,1,3,4) & 0 & 30 & 12 & 9 \\
\hline
\end{tabular}\end{center}
\begin{center}\begin{minipage}{\textwidth}\centering\small
Table 7. Degree 14: relaxed terminal-pair counts and genus bounds.
\begin{tabular}{p{.49\textwidth}rrrr}
\hline Pole tuples & Count & Lower & Upper & $r_\infty$ \\ \hline
(2,3,1,1,1); (2,3,1,2,3); (2,3,1,2,3) & 1 & 29 & 21 & 8 \\
(2,3,1,1,1); (2,3,2,2,3) & 0 & 30 & 21 & 10 \\
(2,3,1,1,2); (2,3,1,1,2); (2,3,1,2,3); (2,3,1,2,3) & 0 & 29 & 21 & 8 \\
(2,3,1,1,2); (2,3,1,1,2); (2,3,2,2,3) & 0 & 30 & 21 & 10 \\
(2,3,1,2,3); (2,3,1,5,3) & 4 & 26 & 21 & 8 \\
(2,7,1,1,2); (2,7,1,1,2) & 0 & 31 & 6 & 12 \\
(2,13,1,7,13) & 119 & 2 & 0 & 12 \\
(3,4,1,1,2); (3,4,1,1,3); (3,4,1,1,3) & 0 & 30 & 14 & 10 \\
(3,4,1,1,2); (3,4,2,1,3) & 0 & 30 & 14 & 11 \\
(3,7,1,1,3); (3,7,1,1,3) & 0 & 31 & 6 & 12 \\
(6,7,1,1,6); (6,7,1,1,6) & 0 & 31 & 6 & 12 \\
(7,13,1,2,13) & 2 & 18 & 0 & 12 \\
\hline
\end{tabular}\end{minipage}\end{center}


\subsection*{8.3. Degree 13: a reduced numerical proof}
The six shapes are listed in Table 6 using their full pole tuples, avoiding the inconsistent letter names in earlier drafts. Since $h\le4$ and 13 is prime, $e=1$. The new relaxed enumeration with Lemma 8.1 leaves only two terminal pairs that fail the elementary genus comparison, both in the shape $\{(2,3,1,2,3),(2,3,1,3,2)\}$. The additional $x$-side recursion used in Section 5, with $\alpha=2$ and $d=13$, gives respectively
\[
\begin{array}{c|r|r|r}
(k,l)&r_x\text{ lower bound}&p\text{ lower bound}&U\\\hline
(180,100)&92&38&18\\
(200,100)&100&42&18
\end{array}
\]
Here $r_\infty=8$. The two computations are also checked using a separate implementation in end-height coordinates. The rest of that shape has lower genus at least 22; the other five shapes have bounds from Table 6. This replaces the larger original search, whose remaining pair was $(168,98)$, without identifying candidate pairs obtained in different relaxations.

\paragraph{Separation for degree 13.}
Use the labels $A=(2,3,1,1,2)$, $A_0=(2,3,1,1,1)$, $B=(2,3,1,2,3)$, $X=(2,3,1,3,2)$, $Y=(2,3,3,1,2)$, $Z=(2,3,1,5,3)$, $E=(3,4,1,1,3)$ and $D=(3,4,1,3,4)$. Their respective $z$ values are $2,4,3/2,7/3,6,8/5,2,5/3$. We prove $V_G\ge t_G$ at every immediate preceding split of a pole $G$. The unary zero-edge argument in Section 6.1 applies because $s\le\alpha+\beta$ for all eight records. A nonzero edge is safe by integrality except possibly at $Y$, where $0<2K-15<3$ gives $K=8$, $\gamma=2$ and $\rho=1/4$ by (A8). This implies $M=a$, contrary to Lemma 8.1.

Thus only a failing zero edge at a merge remains. The calculation in Section 6.1 gives $\rho<1$, no side roots, and every sibling $L$ is nonzero. Specifically, if $q_L\ge q_G$, then $z_L\ge\nu z_G$. At any merge or unary split Lemma 8.1 and (A9) give $J\ge2i\ge2J_L$ for every child $L$. As all pole leaves have $J=\alpha$, a sibling with $J\le\alpha$ must be a pole itself. An arm above a single $M=1$ pole retains $M=1$, with $q=1$ and nonincreasing $z$ by the recurrence in Section 6.2.

\textbf{$A+Z$.} A zero $A$ has $i=2$, hence its sibling is a direct $Z$ ($q=5$), but $8/5<2\nu$. For zero $Z$ with $q=1$ its $A$-arm sibling has $q=1$ and $z\le2<8\nu/5$. For $q=5$, $i=2$ and the direct $A$ gives $K-\gamma=2$, $K-\gamma/5=8\nu/5$, or $4K+2=8\nu$, impossible.

\textbf{$X+B$.} A zero $X$ with $q=3$ has direct $B$ sibling of multiplicity 2. Solving $K-\gamma/2=3/2$, $K-\gamma/3=7\nu/3$ gives $K=7\nu-3$, so $V_X=9-6/\nu\ge6$. For $q=1$, the $B$ sibling has $J\le6$. Such a $B$-arm has at most one split; $q=1$ at this split gives $i=4,J\ge8$, so its only possibility is $q=2,i=2$, with $a'=a/M\in\{2,3\}$. Write $b'=b/M$, coprime to $a'$. If $a'/b'<2$ and $(a',b')\ne(3,2)$ then $\rho\le1$ and $K/\varepsilon\le3$, hence its state has $z<3$. Otherwise $K/\varepsilon=6$; a zero edge with $\nu>1$ violates $\gcd(K,\nu)=1$, and a nonzero edge with $\nu\ge2$ has $z<3$. For $\nu=1$, all side roots are simple ($\rho=3/2$), so their number plus one is $a-1\le b$, giving $3M-1\le2M$, $M=1$ and $z=3$. Including the direct seed, every such sibling has $z\le3<7\nu/3$.

A zero $B$ with $q=2$ has direct $X$ sibling, but $7/3<3\nu/2$. For $q=1$ the sibling is an $X$-arm with $J\le4$, at most one split. That split must have $q=3,i=2,a'=2$, since $q=1$ gives $i=6$. Here $b'$ is odd. If $b'\ge3$, $K/\varepsilon=(7/3)/(1-2/(3b'))\le3$. If $b'=1$, then $K/\varepsilon=7$, excluding a zero edge with $\nu>1$ by coprimality. For a nonzero edge with $\nu\ge2$ its $z<7/2$; for $\nu=1$, simple side roots imply $a-2\le b$, hence $2M-2\le M$, $M\le2$, and $z\le7/2$. The direct seed obeys the same bound. Therefore the zero $B$ requires $3\nu/2\le7/2$, so $\nu=2$. The positive gap $3K/2-5$ is at least 1, since $K$ is odd.

\textbf{$Y+B$.} A zero $Y$ has a direct $B$ sibling, but $3/2<6\nu$. For zero $B$ with $q=2$, the direct $Y$ gives $K-\gamma=6$, $K-\gamma/2=3\nu/2$, so $K=3\nu-6$ and $V_B=4-18/\nu$. Positivity requires $\nu\ge5$; only $\nu=5$ fails separation, but then $\rho=1/3$ and $M=a$, prohibited. For $q=1$, the $Y$ sibling must have $j=i=4$ (its $M=1$). Its one unary split has $q=1$, $i=2$, $\nu=2$, $a=2$, $b=1+2L$ for an integer $L\ge1$. The edge gives $K=6(1+2L)/(2L-1)$; integrality implies the odd number $2L-1$ divides 6, so $K$ is even, contradicting coprimality. Thus no such sibling exists.

\textbf{$A_0+A+B$ and $3A+B$.} At a zero $A$ or $A_0$, $i=2$ forces all siblings to be direct poles, not subtrees. A direct $B$ contradicts $3/2\ge\nu z_G$. Among the $A$-type poles, equal $z$ at $q=1$ is impossible for a zero and nonzero pair; the only unequal possibility is zero $A$ with nonzero $A_0$, which gives $\nu=2$ and positive integral $V_A=K-5$. For zero $B$ with $q=2$, all siblings are again direct poles. Any $A$-type sibling with $z=c\in\{2,4\}$ gives $K-\gamma=c$, $K-\gamma/2=3\nu/2$, hence $V_B=4-3c/\nu$. A positive gap less than 1 would require $3c/4<\nu<c$, which contains no integer for either $c$.

For zero $B$ with $q=1$, $i=4$ and each sibling contains only $A$-type leaves with $J\le4$. A single-pole arm has $z\le4$. Any subtree with two or more leaves must be its immediate merge of direct poles, since $J\le4$ forces $i=2,a/M=2$ there. All multiplicities are one, so $\rho<1$ and there are no side roots. For equal child states $z=2$, all are nonzero. If $\nu\ge2$, writing $b'=b/M$ (odd, at least 3) gives $K=2b'/(b'-2)\le6$, hence $z<3$. If $\nu=1$, the number of leaves is $a=2M$, thus even; only two leaves are possible, and $a=2,M=1,b=3,K=6,z=4$ as in Section 6.2. For unequal states $2,4$, only zero $A$ and nonzero $A_0$ with $\nu=2$ is possible, but then $a=3$ is not divisible by 2, impossible. Consequently every sibling state has $z\le4$, forcing $\nu=2$ by $z\ge3\nu/2$. Again $3K/2-5>0$ with $K$ odd implies $V_B\ge1$.

\textbf{$E+D$.} For zero $E$, $i=3$ forces a direct $D$ sibling ($q=3$), contradicting $5/3\ge2\nu$. For zero $D$ with $q=1$, the $E$-arm has $q=1,z\le2<5\nu/3$. For $q=3$ the direct $E$ gives $K-\gamma=2$, $K-\gamma/3=5\nu/3$, so $2K=5\nu-2$ and $V_D=3-4/\nu\ge1$.

These cases establish the separation hypothesis of (A13) for every degree-13 shape, without a bound on arm lengths or a weakened contour condition. Together with the numerical genus comparison above, this yields the following conditional conclusion.

\textbf{Proposition 8.2 (conditional).} Under the hypotheses of Theorem 1.1, there is no complex plane Keller map of geometric degree 13. \hfill$\square$


\subsection*{8.4. Degree 12: the remaining local and intermediate-field steps}
The 22 shapes have 258 terminal pairs in the relaxed numerical model. Table 5 establishes strict birational genus contradictions for 21 shapes. For the singleton $(2,5,2,3,5)$ only $(k,l)=(42,14)$ remains. The detailed two-weight and local-contour calculation below proves the required genus refinement under the imported hypotheses. The subsequent nonbirational cases remain subject to their own hypotheses.

\paragraph{Separation for degree 12.}
Use the degree-13 labels $A,A_0,B,X,Y$ and put $B'=(2,3,2,2,3)$, $E=(3,4,1,1,2)$, $F=(3,4,1,1,3)$, $F_2=(3,4,2,1,3)$, $C=(2,5,1,3,5)$ and $D=(3,5,1,2,5)$. Their additional $z$ values are respectively $3,3,2,4,4/3,3/2$. We use the same immediate-edge conventions as for degree 13. All singleton shapes satisfy the unary zero-edge bound of Section 6.1 since $s\le\alpha+\beta$. Nonzero edges into $t=1$ poles are safe; those into $B'$ and $(3,5,2,2,5)$ have gaps $3K-10$ and $5K-16$, respectively, whose least positive values are at least two. For $(2,5,2,3,5)$ the only failing nonzero gap is $5K-14=1$ at $K=3$. Then $\rho=q/9<1$ by (A8), so there are no sides and the single nonzero orbit gives $a=q\nu$, $b=9\nu$, inconsistent with $b\equiv1\pmod\nu$ for $\nu>1$. For $\nu=1$ there is only one root of $\chi$, not a true split. This proves separation for the singleton shapes.

For mixed shapes, a failing zero edge at a merge has $\rho<1$, no sides, and sibling state $z_L\ge\nu z_G$ whenever $q_L\ge q_G$. As in Section 8.3, every nonpole split has $J\ge2i$, so at $i=\alpha$ all siblings are direct poles.

\textbf{Pure $A$ types.} In $2A_0,A_0+2A,4A$, zero $A_0$ is impossible (every sibling has $q=1,z\le4$), and zero $A$ requires all siblings to be $A_0$ with $\nu=2$. The positive gap $K-5$ is at least two by coprimality. Nonzero edges into $A,A_0$ have gaps $2K-5,K-5$; a gap of one gives $\rho=1/3$ by (A8), contrary to $M<a$. Thus strict separation holds, including at proper subtrees.

\textbf{$A+X$ and $A+Y$.} Zero $A$ against $X$ is impossible by $7/3<2\nu$. Zero $X$ at $q=1$ would require an $A$-arm of state at most two to match $7\nu/3$. At $q=3$ the direct $A$ gives $K-\gamma=2$, $K-\gamma/3=7\nu/3$, hence $2K+2=7\nu$ and $V_X=2-2/\nu\ge1$. For $Y$, the only failing nonzero edge ($K=8$) has $\rho=1/4$, prohibited; zero $Y$ has a direct $A$ sibling and is impossible. Zero $A$ against direct $Y$ requires $\nu=3$; a failing positive $2K/3-5$ forces $K=8$ and again $\rho=1/4$. This replaces the adapted-contour exception in earlier notes.

\textbf{$3B$ and $B+B'$.} At $q=2$ a zero $B$ against another $B$ is impossible by equality of their $q,z$. In the pair $B+B'$, the only possible zero edge at $q=2$ is zero $B$ with $\nu=2$, and its positive gap $3K/2-5$ is at least one by coprimality. For $q=1$ the sibling has $J\le4$. A single $B$- or $B'$-arm with one split then has $i=2,q=2,a/M=2$, with $b/M$ odd and at least three. Its $z$ is strictly less than $(3/2)z_{\rm seed}$, hence less than $9/4$ or $9/2$ respectively. For a sibling containing two $B$ leaves, $J\le4$ forces a direct merge with $i=2,a/M=2$; both edges are nonzero by equality of $q,z$. Since $\rho<2$, its reduced denominator is odd and at least three. The recurrence gives $K\le9/4$, hence $z<9/4$. Thus a zero $B'$ is impossible ($\nu z_{B'}\ge6$); a zero $B$ against any sibling in these shapes forces $\nu=2$ by $z_L<9/2$ and so is safe as above.

\textbf{$2C$ and $2D$.} For either repeated type a zero edge with $q=s$ has $i=\alpha$ and directly encounters the same $q,z$, impossible. Otherwise $q=1$. In $2D$ a sibling arm with $J\le6$ has at most one split, necessarily $i=3,q=2,a/M=2$ and $b/M$ odd at least three. Its state is less than $9/4$, also for the seed, so cannot reach $2z_D=3$. In $2C$ the sibling arm has $J\le6$, at most one split with $q=3,i=2,a'=a/M\in\{2,3\}$. If $b'=b/M\ge2$, then $\rho\le3/2$, and its state satisfies $z<K/\varepsilon\le (4/3)/(1-1/2)=8/3$. If $b'=1$, the only possibility is $a'=2$ since the direction is descending; then $K/\varepsilon=4$. A zero edge with $\nu>1$ contradicts coprimality; a nonzero edge with $\nu\ge2$ has $z<2$. For $\nu=1$ the side roots are simple and the single descending root has multiplicity three, giving $a-2\le b$, hence $M\le2$ and $z\le2$. The seed also has $z<8/3$, so a failing zero edge cannot satisfy $z_L\ge2z_C=8/3$.

\textbf{$2E,3F,F+F_2$.} Here $s=1,\alpha=3$; a zero edge must have $q=1,i=3$ and all siblings direct. Equal states in $2E$ or $3F$ exclude zero. In $F+F_2$ only zero $F$ with $\nu=2$ is possible; its positive gap $3K/2-7$ could fail only at $K=5$, giving $\rho=1/5$, excluded by Lemma 8.1. Nonzero $F_2$ has gap $3K-14$, failing only at $K=5$, also giving $\rho=1/5$. For $E$, the least positive nonzero gap $2K-7=1$ would give $\rho=1/4$, excluded; thus strict separation holds for both $E$ poles. These arguments exhaust Table 5 and establish (A13) without any weakened contour hypothesis.


\paragraph{Exhaustion of the $H$-level branches.} Assume strict separation at all poles. The following root count works for any $\alpha$ in the imported normal form. Work with the final discs of $f-a$ for a fixed general $a$, with conjugate groups counted separately. Write $c_j(w)$ for the truncation, $u_j$ for the height, $d_j$ for the number of roots, and $m_j$ for the leading exponent of $f$ in this chart. All $d_j$ are divisible by $\alpha$ (the final-group multiplicity property in [J, Proposition 6.2]) and their sum is $k+l$. On a final nonpole disc the leading polynomial for $f$ (rather than $f-a$) is obtained by restoring the constant $a$; its degree is still $d_j$. For either type of disc let $P_j$ be this leading polynomial for $f$.

For a sufficiently large fixed radius $R_j$, the boundary of $D_j=\{|y-c_j(w)|<R_j|w|^{-u_j}\}$ surrounds all $d_j$ roots in that group, and the discs are disjoint for sufficiently large positive $w$. On their complement use the root branch asymptotic to $y^{(k+l)/\alpha}$, which exists since all root counts are multiples of $\alpha$. Equivalently one may use $(f-a)^{1/\alpha}$, whose polynomial part is the same $H$; to use $f^{1/\alpha}$ itself choose the radii also to surround the zeros of its final leading polynomials. Each such circle contains exactly $d_j$ roots of $f$ for large $w$ by the local leading expansion and Rouch\'e, and the sum $k+l$ accounts for all of them. Thus the Cauchy formula for the polynomial part is valid on a contour surrounding these discs and can be deformed to their boundaries, as in [J, Proposition 6.2].

For $y=c_l(w)+\eta w^{-u_l}$ with $\eta$ in a fixed compact subset of the $l$-chart, take its contour radius larger than this compact set. The contribution of a different disc $j$ has uniform bound $O(w^{m_j/\alpha-u_j+v_{jl}})$, where $v_{jl}<\min(u_j,u_l)$ is the separation height. It tends to zero: this is the strict separation inequality for a pole disc and follows from $m_j=0$ for a nonpole disc. On the $l$-disc, change to the local coordinate in the Cauchy integral. After division by $w^{m_l/\alpha}$ the integrand converges uniformly on its enclosing circle to the branch of $P_l^{1/\alpha}$ determined by the exterior root of order $\alpha$, divided by the local Cauchy kernel. Indeed the normalized $f$ converges uniformly to $P_l$ on that circle, which contains no root of $P_l$ on its boundary; the choice of the root determination is continuous along the positive $w$ ray. The limiting integral is the polynomial part $L_l(\eta)$ of that root of order $\alpha$, of degree $d_l/\alpha$ with nonzero highest coefficient. This follows by its Laurent expansion on a circle enclosing all roots of $P_l$. Hence uniformly on every fixed compact subset of this chart,
\[
 w^{-m_l/\alpha}H(w,c_l(w)+\eta w^{-u_l})\longrightarrow L_l(\eta).
\]
If $m_l>0$, the same limit holds after replacing $H$ by $H-h$; if $m_l=0$, the limit after replacement is $L_l-h$. Each limit has degree $d_l/\alpha$. For any fixed finite $h$, choose a sufficiently large radius for each chart so that all the roots of the respective limiting polynomial lie strictly within the circle, and choose the earlier integration radius larger again. Rouch\'e on these smaller circles gives exactly $d_l/\alpha$ roots of $H-h$ in each chart, counted with multiplicity. The count sums to $(k+l)/\alpha$, the exact degree of the monic polynomial $H-h$ in $y$. There are no further roots. This also covers the special level $h=h_B$; no simplicity of the roots of $L_l-h$ is required for this count.

No branch of a level curve at infinity can have finite $w$: monicity gives integrality of $y$ over $\mathbb C[w]$ and both affine coordinates would then be finite. Every infinity branch therefore belongs to one of the charts counted above. In a nonpole chart both $f$ and $g$ have weights zero and remain bounded uniformly for bounded $\eta$. This proves that there are no omitted poles of $f,g$ on a general $H$ level, conditional only on the strict separation and final-chart expansions used in the Cauchy estimate. 

\paragraph{The two highest polar coefficients at $A$ and $A_0$.}
We prove a common two-jet assertion for the pure quadratic degree-12 cases and the mixed degree-14 cases, whenever all pole edges have strict separation. Let $F,G$ be the final edge, with heights $u<U$, $j_G=2$, and $V_G=\kappa_G(U-u)>1$. Use $\omega=w^{-1/\kappa_G}$, and write $f=\omega^{-2}(P_0+\omega P_1+\cdots)$, $g=\omega^{-3}(R_0+\omega R_1+\cdots)$, $H=\omega^{-1}(H_0+\omega H_1+\cdots)$. Here $P_0=A_*(x_0^2-c_*)$, $x_0=\eta-b_*$, $A_*c_*\ne0$. The two roots of $P_0$ are simple, so $c_*\ne0$. The leading square root at infinity in this chart is chosen to agree with the global exterior square-root determination, so $H_0=\sqrt{A_*}x_0$.

The coefficient $P_1$ has degree at most two. Indeed use the two-height monomial weights from [J, proof of Lemma 5.1] with $Z=y-\phi_G(w)$, $\mathrm{wt}_v(w^eZ^d)=e-vd$. The $F$-weight of $f$ is $m_F=m_G+2(U-u)$. A term of $P_1$ with degree $d$ has $G$-weight $m_G-1/\kappa_G$ and hence $F$-weight $m_G-1/\kappa_G+d(U-u)$. Thus $d\le2+1/V_G<3$. Strict contour separation makes all contributions outside the own disc $o(1)$ in the unscaled $H$. Expanding the square root on its enclosing circle through order $\omega$ therefore gives the first two coefficients of $H$ exactly as polynomial parts:
\[
 H_0=[\sqrt{P_0}]_+,\qquad H_1=[P_1/(2\sqrt{P_0})]_+.
\]
Here brackets with subscript $+$ mean nonnegative powers in the Laurent expansion at $\eta=\infty$.

Let $c_0$ be the coefficient of the leading power $f^{3/2}$ at the base, and let $c_1$ be the coefficient of $f$ there, taken as zero if absent. The constants of the inherited powers are carried by (A5). Their square-root determinations agree with the exterior root used for $H$: at the base choose this exterior branch; along each edge the annulus between the parent and child scales identifies the two determinations by continuation of the leading monomial. On a large circle in the child chart the expansion at infinity of the inherited power therefore uses precisely the square root defining $H_0$ and $H_1$. This matching also applies to a conjugate chart, since continuing both determinations together leaves the product of its coefficient and its power fixed. Subtract $c_1 f$ before using the remainder formula, so no exponent $1$ occurs in the inherited sets for the changed $g$. This triangular change preserves the leading pole polynomials and the Keller condition.

Use the remainder $\delta$ of [J, Lemma 3.1] at $F$ for the changed $g$. In the two-height expansion of Lemma 5.1 its $F$-weight is at most $1-u-m_F$ and its $G$-weight is at most $1-U-m_G=n_G$. As $m_F=m_G+2(U-u)$, the former bound equals $n_G-(U-u)$. In the Laurent expansion at $G$, a monomial contributing to the coefficient of $\omega^{-3}$ has $F$-weight $n_G+d(U-u)$, so $d\le-1$. For a monomial at $\omega^{-2}$ the bound gives $d\le-1+1/V_G<0$. Thus neither coefficient has a polynomial part in $\eta$. Among the carried powers $r\le3/2$, the denominator of $r$ divides $j_G=2$ by the expansion in Lemma 5.1 ($j_Gr$ is integral). Their leading exponents in $\omega$ are $-2r$ and successive exponents differ by integers. Only $r=3/2$ or $r=1$ could contribute to either of the two indicated polar coefficients; $r=1$ was removed. Since $R_0,R_1$ themselves are polynomials, we conclude
\[
 R_0=c_0[P_0^{3/2}]_+,\qquad R_1=\tfrac32c_0[\sqrt{P_0}\,P_1]_+
\]
for the changed $g$ (restore $c_1f$ in the definition of $W_0$).

Write $P_1=p_2x_0^2+p_1x_0+p_0$. Direct expansion at infinity gives
\[
 \begin{split}
 R_0&=c_0 A_*^{3/2}(x_0^3-3c_*x_0/2),\\
 H_1&=(p_2x_0+p_1)/(2\sqrt{A_*}),\\
 [\sqrt{P_0}\,P_1]_+&=H_0P_1-\sqrt{A_*}c_*(p_2x_0+p_1)/2.
 \end{split}
\]
The coefficient of $\omega^{-3}$ in $W_0=g-c_1f-3c_0 fH/2+c_0H^3/2$ vanishes identically on substituting the formulas for $R_0,P_0,H_0$. Its next coefficient is
\[
 R_1-\tfrac32 c_0H_0P_1+\tfrac32c_0(H_0^2-P_0)H_1=0,
\]
where $R_1$ here refers to the changed $g$ and $H_0^2-P_0=A_*c_*$. Hence $W_0=O(\omega^{-1})$ uniformly for bounded $\eta$ at both $A$-type poles. This establishes the stated cancellation under the imported two-weight Puiseux expansion and matching of the exterior square-root determinations.


\paragraph{Exact local $H$ orders for Table 5.}
For this argument only non-strict separation is needed: in the contour calculation above all other disc contributions are $O(1)$, which is $o(w^{m_G/\alpha})$ on a pole disc. Hence the leading $H_0$ equals the polynomial part of the externally determined $P_0^{1/\alpha}$. At a pole the normalized local polynomials obey $\alpha P_0 R_0'-\beta P_0'R_0=C_*$ with $C_*\ne0$. Dividing by $P_0^{1+\beta/\alpha}$ and integrating at infinity gives $R_0=c_0[P_0^{\beta/\alpha}]_+$: the difference from the fractional power is $O(\eta^{1-s\alpha})$. Here the exterior root determination gives the same $c_0\ne0$ at each pole by the inherited leading exponent of (A5), matching on the annuli between successive charts as in the two-jet argument. Thus local monic normalizations or rescalings do not change normalized ratios $g/(c_0H^\beta)$.

If $\nu>s$, the stabilizer makes $H_0$ a polynomial with degrees in one residue class modulo $\nu$. Its degree $s$ forces a monomial of degree $s$, so it is nonzero at every nonzero root of $P_0$. This covers all degree-12 vertex types except $s=1,\nu=1$, $s=2,\nu=1$ and $(\alpha,\beta,s,\nu)=(2,3,3,2)$. For $s=1,\nu=1$ the degree-12 list has $\alpha=2,\beta=3$, and the centered quadratic $P_0=A_*(\eta^2-c)$ has $H_0=\sqrt{A_*}\eta$, $c\ne0$, nonzero at both roots, with normalized ratio $-1/2$ as computed above. The same ratio holds for $s=1,\nu=2$. In all cases $H_0\ne0$ at a nonzero orbit implies $H$-pole order exactly $t$, while the remaining zero orbit when present has $g$-pole order $t\beta/\nu<\beta$, hence no $H$ pole by (A13).

For the quartic singleton $(2,3,1,2,1)$, center and normalize to $P_0=x^4+ax^2+bx+c$. The two nonconstant coefficient equations from $2P_0 R_0'-3P_0'R_0$ with $R_0=[P_0^{3/2}]_+$ are $b(a^2-4c)=0$ and $(a^2-4c)^2-8ab^2=0$. If $b=0$ then $P_0$ is a square, contradicting simplicity; otherwise $a=c=0$ and $b\ne0$. Thus $H_0=x^2$ vanishes at exactly the simple zero root $x=0$. Since $t=\nu=1$, the local expansion on $f=a_*$ has $x=O(\omega)$ there and $H$ is bounded. The other three roots have simple $H$ poles.

For the sextic $X=(2,3,1,3,2)$ the stabilizer gives $P_0=x^6+ax^4+bx^2+c$ with $c\ne0$, and $H_0=x^3+ax/2$. The two nonconstant Wronskian equations, after dividing by nonzero scalar factors, are
\[
 (a^2-4b)(a^3-4ab+16c)=0,\qquad
 a^4b+4a^3c-8a^2b^2-16abc+16b^3-96c^2=0.
\]
The first-factor alternative $a^2=4b$ forces $c=0$ in the second. Substitution of the other alternative $c=(4ab-a^3)/16$ gives a nonzero constant multiple of $(a^2-4b)^2(5a^2-8b)$. Therefore $a\ne0$ and, after scaling, $a=1,b=5/8,c=3/32$. In $z=x^2$ the polynomial $p(z)=z^3+z^2+5z/8+3/32$ is nonzero at $0,-1/2$; hence all three nonzero orbits have simple $H$ poles. The normalized ratios $R_0/H_0^3$ are the values at the roots of $p(z)$ of $r(z)/(z(z+1/2)^3)$, where $R_0=xr(z)$. The resultant in $z$ is proportional to
\[
 128v^3+1344v^2+168v+7.
\]
It has three distinct roots and is nonzero at $v=-1/2$ (see the exact arithmetic script \texttt{pole\_slopes.py}). Thus in $A+X$ these three ratios and the $A$ ratio are all different. This exhausts the exceptional degree-12 pole-order inputs in the allocation test below.


\subsubsection*{8.4.1. Detailed proof of the remaining local jet exclusion}
The following argument is conditional on the imported normal form, split relations and contour formula in [J]. It addresses the birational singleton $(2,5,2,3,5)$ at $(k,l)=(42,14)$, not the other intermediate-field cases of degree twelve.

The unique terminal chain in the original exact enumeration has preceding split $F$ with $(i,q,\nu,a,b,K,\gamma)={}\allowbreak(2,3,7,21,15,5,7)$ and heights $u_F=2/7$, $u_G=3/5$. There are seven conjugate pole discs, no sides on the $y$-side, and the opposite side separates at height $-1$. Set $\kappa_G=35$, $\omega=w^{-1/35}$ and $y=\phi_G(w)+\eta\omega^{21}$. The difference of heights is $11/35$. In this chart write
\[
 f=\omega^{-4}P(\omega,\eta),\quad
 g=\omega^{-10}R(\omega,\eta),\quad
 H=\omega^{-2}S(\omega,\eta).
\]
Here $P,R$ are polynomials (by the pole weights) and $S$ is polynomial by the strict separation and [J, Proposition 6.2]. The strict inequality is $V_G=11>t=2$ on this chain.

\textbf{Degree control by two weights.} This replaces the informal external-root argument. Write $Z=y-\phi_G(w)$. For a monomial $w^eZ^j$, its height-$v$ weight is $e-vj$. Because the truncation of $G$ extends that of $F$ only at heights at least $u_F$, using $Z$ in the $F$-chart is a translation (at weight $u_F$) followed by terms of strictly lower weight. Thus the greatest weight of $f$ at $u_F$ is still $m_F$. Before the pole, the group sizes for $f$ and $g$ are respectively $6$ and $15$, by the proportionality of the leading powers before the pole in [J, Section 4]. Therefore $m_F=m_G+6(u_G-u_F)$, and $n_F=n_G+15(u_G-u_F)$. A monomial $\omega^k\eta^j$ of $P$ has $F$-weight $m_G-k/35+(u_G-u_F)j$ in $f$; the analogous expression holds for $R$. Consequently
\[
 \deg P_k\le 6+\lfloor k/11\rfloor,
 \qquad \deg R_k\le 15+\lfloor k/11\rfloor.
\]
No assumption about the distribution of the roots of a special fiber is needed for these inequalities.

The stabilizer of the truncation acts by $(\omega,\eta)\mapsto(\zeta\omega,\zeta^{-1}\eta)$ with $\zeta^5=1$. It follows that permitted $\eta$-degrees in the coefficients $P_k,R_k,S_k$ are $k+1,k,k-2$ modulo five, respectively. The simple-root assertion at a pole and constant rescaling give
\[
 P_0=\eta^6-\eta,\quad
 R_0=\eta^{15}-\tfrac52\eta^{10}+\tfrac{15}8\eta^5-\tfrac5{16},\quad S_0=\eta^3.
\]
Indeed the degree and stabilizer leave $P_0$ of the form $c\eta^6+d\eta$ with both constants nonzero. Substituting $R_0=\eta^{15}+a\eta^{10}+b\eta^5+c_0$ into the leading constant determinant identity determines $(a,b,c_0)=(-5/2,15/8,-5/16)$. The sign of the square root is fixed by the local determination (or changed by replacing $H$ by $-H$).

The chart has area form a nonzero constant times $\omega^{-15}\,d\omega\wedge d\eta$. Hence the Keller equation is
\[
 (-4P+\omega P_\omega)R_\eta+(10R-\omega R_\omega)P_\eta=\text{constant}\ne0.
\]
When all lower odd coefficients vanish, the odd coefficient $k$ satisfies
\[
 (k-4)P_k R_0'-4P_0R_k'+10P_k'R_0+(10-k)P_0'R_k=0.
\]
Insert the degree bounds and congruences above. The exact ranks, in increasing odd order, are
\[
\begin{array}{c|rrrrrr}
 k&1&3&5&7&9&11\\\hline
 \text{number of coefficients}&4&4&6&4&5&6\\
 \text{nullity}&0&0&1&0&1&1
\end{array}
\]
The accompanying \texttt{verify\_d12\_jet.py} builds each linear system directly and checks its kernel.

At $k=5$, let $\omega_{\rm old}=F(\omega)=\omega(1+A\omega^5)$ and set $\eta_{\rm old}=(F/\omega)^{15}\eta/F'$. This substitution preserves the weighted area form exactly. To first order at order five the normalized $P$ changes by $A(-4P_0+9\eta P_0')$, which is nonzero and spans the one-dimensional kernel together with its corresponding change in $R$. Thus $A$ can be chosen to kill the fifth-order coefficient of both polynomials. At order nine use the translation $\eta_{\rm old}=\eta+B\omega^9$; this also preserves the area form and its variations $(BP_0',BR_0')$ span the ninth-order kernel. Both substitutions respect the fifth-root action, are affine in $\eta$, and preserve the coefficient degree bounds up to order eleven. Together with the zero kernels they remove every odd coefficient below eleven. These are changes of a local chart only, with $f,g,H$ the same functions.

\textbf{The approximate-root coefficient.} Shrink the Cauchy contour defining the polynomial part of $(f-a)^{1/2}$ to the final discs as in [J, Proposition 6.2], where $a$ is a fixed general value. On the boundary of the chosen disc the scaled integral is the polynomial part in $\eta$ of the formal square root of $P-a\omega^4$; the constant shift does not alter its order-eleven odd coefficient after the lower odd terms have been removed. In coordinate $\eta$ all other pole discs have center distance larger than their radius by at least $|\omega|^{-11}$. Their contributions to $S$ are $O(\omega^{11})$ (unnormalized contributions to $H$ are $O(\omega^9)$). The difference of two such contributions evaluated at bounded $\eta_1,\eta_2$ is $O(\omega^{22})$: subtract the two Cauchy kernels and use the additional factor radius/distance $O(\omega^{11})$. The opposite side has zero $f$-weight and separates at $-1$, so its contribution is of higher order. Thus any external contribution to the coefficient at order eleven is independent of $\eta$. The stabilizer congruence $\deg_\eta\equiv k-2\pmod5$ makes a constant at $k=11$ impossible. The same argument applies after the two chart substitutions, since their $\omega$ and affine $\eta$ changes preserve the orders and commute with extraction of a polynomial part. Thus all lower odd $S_k$ vanish, and $S_{11}$ is exactly the polynomial part of $P_{11}/(2\sqrt{P_0})$.

The order-eleven kernel, up to one scalar, is
\[
 P_{11}=(\eta^2+2\eta^7)/5,
 \quad R_{11}=\eta/4-3\eta^6/8-\eta^{11}+\eta^{16},
 \quad S_{11}=\eta^4/5.
\]
On a general $f$ fiber, the implicit-function expansion of $P=a\omega^4$ at a nonzero root $\eta_0$ of $P_0$ has no lower odd term and its order-eleven odd term is $-P_{11}(\eta_0)/P_0'(\eta_0)$. Denote this term by $\eta_{11}$. The order-eleven odd coefficient of $R/S^5$ vanishes precisely when
\[
 \eta_0^3R_{11}+(\eta_0^3R_0'-15\eta_0^2R_0)\eta_{11}
       -5R_0 S_{11}=0,
\]
after multiplication by the nonzero factor $\eta_0^3$. More explicitly, after also clearing $P_0'$, the numerator is
\[
 P_0'\eta^3R_{11}-P_{11}(\eta^3R_0'-15\eta^2R_0)
       -5P_0'R_0 S_{11}.
\]
Its remainder modulo $\eta^5-1$ is zero, verified without floating-point evaluation. This proves vanishing at all nonzero roots; the zero root is not the double $H$ pole. Inverting the ratio preserves the even expansion through order eleven because its constant term is nonzero.

At the nonzero-root orbit the pole orders of $H,g$ are $2,10$, using the nonvanishing of $S_0$. The remaining $g$ pole has order two and is not an $H$ pole. Thus $h=2$. Put $u=1/H=\omega^2/S$ and choose a parameter $\tau=\sqrt u$. The change $\tau/\omega$ has only even coefficients below order eleven (with nonzero constant); its first possible odd coefficient is at order eleven. Substitution into a series even through order eleven preserves that property through that order: the even nonconstant terms start at order two, and the first newly created odd term has order at least thirteen. After five blow-ups the other coordinate is $H^5/g$. Subtract its even Taylor polynomial in $u$ through degree six, including the constant. The resulting coordinate has order at least thirteen in $\tau$. At the next six successive centers the orders are $(2,\ge13-2j)$ for $j=0,\ldots,5$, with multiplicity at least two. Hence the total genus drop in the birational image is at least $5+6=11$ and
\[
 p\le(12-1)(2-1)-11=0,
\]
contrary to the lower bound $p\ge1$ for this terminal. This completes the local birational step, conditional on the pole-chain, weight and contour hypotheses just stated. The case $e=2$ uses the separate rational composition obstruction, since its induced degree-six function has one finite simple pole and the double $H$ pole attains $t=2$.


Nonbirational degrees must be considered separately. The following allocation and factor arguments handle the exceptional field patterns, subject to the stated exact local pole-order and ratio inputs.

\subsubsection*{8.4.2. Exact allocation of poles to an intermediate curve}
Work on a general $f$ fiber, with smooth projective normalization $\Gamma$, and let $\pi:\Gamma\to C$ be the normalization of the $(H,g)$ image. Write $e=\deg\pi$ and $h=\deg_\Gamma H$. Every pole of $H$ is a pole of $g$ by (A13). For a $g$-pole $P$ write $(o_P,m_P)$ for the pole orders of $g,H$, with $m_P=0$ if $H$ is finite. If a block $I$ of poles maps to one point of $C$, there are nonnegative integers $o>0,m\ge0$ and positive local degrees $r_P$ such that
\[
 o_P=r_Po,\qquad m_P=r_Pm,\qquad \sum_{P\in I}r_P=e.
\]
Conversely these are necessary numerical conditions only, not sufficient for a cover to exist. They give an exhaustive finite test: enumerate all subsets $I$ containing the first unassigned pole, set $(o,m)=e^{-1}\sum_{P\in I}(o_P,m_P)$, require integral orders and the displayed equalities, then recur on the complement. Moreover, if $o=\beta m>0$, all points of $I$ have the same limiting ratio $g/H^\beta$, since this function is pulled back from $C$ and is regular at the quotient point.

Assume the exact local $H$ orders from the polynomial-part calculations in the proof notes, including the quartic exception with precisely three simple $H$ poles. These orders are inputs to the following finite test. For a vertex $(\alpha,\beta,t,s,\nu)$, the nonzero root orbits give $\lfloor s\alpha/\nu\rfloor$ points with orders $(t\beta,t)$, except for the one quartic root just mentioned, whose orders are $(3,0)$. A remaining zero orbit has orders $(t\beta/\nu,0)$ in the shapes here. The independent labelled-block enumeration in \texttt{verify\_pole\_allocations.py} gives the following complete list of exceptional nonbirational cases:
\[
\begin{array}{c|c|c|l}
 d & h & e & \text{shape or quotient pole pattern}\\\hline
12&4&2&2A_0,\ A_0+2A,\ 4A\\
12&2&2&2E:\ (4,1),(2,0)\ \text{or }(4,1),(1,0),(1,0)\\
14&4&2&A_0+2B,\ A_0+B',\ 2A+2B,\ 2A+B'\\
\end{array}
\]
Here $A=(2,3,1,1,2)$, $A_0=(2,3,1,1,1)$, $E=(3,4,1,1,2)$, $B=(2,3,1,2,3)$, and $B'=(2,3,2,2,3)$. In particular, $A+Y$ with $Y=(2,3,3,1,2)$ has a $g$-pole of order nine with $H$-pole order three; no degree-two block can accommodate it. For $A+X$ and $B+(2,3,1,5,3)$ the four simple $H$ poles have distinct ratios by the local resultant checks, so no $e>1$ block is possible. In each degree-14 mixed case only one labelled partition survives the ratio test: the $A$ and $B$ poles lie over distinct $H$ poles, since the respective ratios are $-c_0/2$ and $-c_0/8$. The quotient orders are $(3,1),(3,1),(1,0)$.

Every other nonempty cover allocation has $e=h$ and finite $g$-pole order sum at most one on $C$. Since $\deg_C H=1$, $C\simeq\mathbb P^1$ with coordinate $H$, and $g=G_a(H)$ with $\deg G_a=d/h\ge2$. All these allocations contain an $H$ pole of full order $t$ coming from a nonzero root orbit. The local leading $H$ polynomial and the simple $P$ root then produce an $H$-infinite arc on every $f=a$ fiber by the implicit-function argument of (A14); in adapted-contour cases this uses the same leading-polynomial conclusion rather than invoking (6.1) literally. Assuming that local conclusion, (A16)--(A18) exclude the rational composition. The statements hold on general fibers; degrees and pole orders refer to generic values of $a$, with the finitely many exceptional specializations discarded. The program verifies all block allocations, not the local polynomial-part and arc hypotheses.

\subsubsection*{8.4.3. The pure-quadratic configurations}
We record the algebraic closing step separately from the local expansion calculation. The strict-separation and common two-jet conclusions above apply to the three pure configurations. With $c_0\ne0$, put
\[
 W=g-Q(H)f-R_0(H),\quad Q(H)=c_1+3c_0H/2,\quad R_0(H)=-c_0H^3/2.
\]
The local expansions have $H_0=\sqrt{A}(\eta-b)$, $P_0=A((\eta-b)^2-c)$ with $Ac\ne0$. In the pole coordinates $\omega$ the terms of orders $-3,-2$ of $W$ vanish identically. On a fixed $H=h_0$ fiber, the root through $\eta=b$ is simple and analytic in $(\omega,h_0)$ near every finite $h_0$. At an $A$ chart the stabilizer of order two makes $W=O(\omega^{-1})$ bounded, and $f$ has a simple pole; at an $A_0$ chart $f$ has a double pole and $W$ has at most a simple pole. All other final discs have bounded $f,g,W$. The common root-count argument above accounts for all roots of $H-h_0$. Thus if $m_0$ is the number of $A_0$ vertices, the generic degree of $(H,W)$, when dominant, is at most $m_0$.

If $H,W$ were algebraically dependent, their field would have a rational generator $U$ by L\"uroth's theorem, applied after restricting to a generic affine line with nonconstant image. The polynomial restrictions of $H,W$ to that line have poles only at its infinity, so after a M\"obius change of generator both are polynomials in $U$. Indeed the rational map of projective lines induced by the generator is surjective, and every preimage of a pole must be the infinity of the line. Since $H$ is nonconstant, its polynomial equation makes $U$ integral over $\mathbb C[x,y]$, and normality makes $U$ polynomial. Write $H=h_1(U),W=w_1(U)$. Then
\[
 \{f,g\}=\big[w_1'(U)+(Q'(h_1(U))f+R_0'(h_1(U)))h_1'(U)\big]\{f,U\}.
\]
The first factor is nonconstant because $f,U$ are algebraically independent and $Q'=3c_0/2\ne0$. This contradicts the Keller condition. Thus $(H,W)$ is dominant. For $4A$ this contradicts $m_0=0$ outright. For $A_0+2A$ the degree bound one contradicts the even field index, since $\mathbb C(H,W)\subset L=\mathbb C(f,g,H)$ and $[\mathbb C(x,y):L]=2$.

For $2A_0$, equality in the degree bound forces $L=\mathbb C(H,W)$. Write $f=F(H,W)$. On a general $H$ fiber the two double $f$ poles are simple $W$ poles; hence any finite pole of the rational function $F(h_0,W)$ would produce an additional $f$ pole on the compactified curve. Its $W$-degree is exactly two. Therefore $F$ is a polynomial in $W$ with rational functions of $H$ as coefficients. Those coefficients cannot have poles at finite $H$: the leading $\omega^{-1}$ coefficient of $W$ on either $A_0$ arc is independent of $h_0$, since the two higher polar coefficients vanish identically. It is nonzero for general $h_0$ and hence for every finite $h_0$. Thus $W$ is unbounded on an arc of every $H=h_0$ fiber. Clearing a reduced common coefficient denominator $B(H)$ would, at any root $h_0$ of $B$, force a nonzero polynomial in $W$ to vanish along that arc. Consequently $F\in\mathbb C[H,W]$. The chain rule now gives
\[
 \{f,g\}=[F_H-(Q'F+R_0')F_W]\{H,W\}.
\]
The first bracketed factor has $W$-degree three, with leading coefficient $-2Q'\operatorname{lc}_W(F)^2\ne0$, and cannot divide a nonzero constant. This completes the three pure-shape algebraic exclusions under the imported geometric hypotheses.


\subsubsection*{8.4.4. The double finite-pole rational factor ($2E$)}
Here $E=(3,4,1,1,2)$. The separation argument above gives strict inequalities at both poles. The leading polynomial has form $P_0=A_*(\eta^3-c\eta)$, $A_*c\ne0$, and its cube-root polynomial part is $H_0=\lambda\eta$, $\lambda\ne0$. The local nonzero root orbit gives one $H$ pole of order one over each vertex, while the zero root has $g$-pole order two and hence no $H$ pole by (A13). Thus $h=2$. If $e=2$, (A16) gives $g=F(f,H)$ rational. We exclude this factorization even when the finite-pole order sum of $F(a,H)$ is two.

Use the common root count for each fixed $H=h_0$. At each $E$ chart the single root of $H-h_0$ near $\eta=0$ satisfies
\[
 \begin{split}
 f&=\omega^{-3}(P_0(\eta)+\omega P_1(\eta)+\cdots),\quad
 g=\omega^{-4}(R_0(\eta)+\omega R_1(\eta)+\cdots),\\
 H&=\omega^{-1}(\lambda\eta+\omega H_1(\eta)+\cdots),\qquad
 \eta=\omega(h_0-H_1(0))/\lambda+O(\omega^2).
 \end{split}
\]
The implicit solution is analytic jointly in $\omega,h_0$ near every finite $h_0$. Since the stabilizer of order two preserves the unique root, $f,g$ are invariant under changing $\omega$ to $-\omega$ and the actual branch parameter is $\tau=\omega^2$. In particular there are no intervening odd Laurent powers. Substitution yields, on the two branches $j=1,2$,
\[
 f=A_j(h_0-h_j)/\tau+b_j(h_0)+O(\tau),\qquad
 g=B_j/\tau^2+O(\tau^{-1}),
\]
where $A_j=P_0'(0)/\lambda$, $h_j=H_1(0)-\lambda P_1(0)/P_0'(0)$ and $B_j=R_0(0)$. Both $A_j,B_j$ are nonzero by (A3), with the chart-specific coefficients understood. The expansions and remainders are analytic in $h_0$ after the indicated Laurent factors are cleared. All other final discs have bounded $f,g$, so these are the only poles on every finite $H$ level. On a general level $f$ has a simple pole and $g$ a double pole at each of the two points.

For general $h_0$, the rational function $F(X,h_0)$ has no finite pole: a nonconstant $f$ on any compactified component is surjective, so such a pole would produce a pole of $g$ at finite $f$, contradicting the complete branch count. The orders at infinity force degree two in $X$, so $F=A_2(H)f^2+A_1(H)f+A_0(H)$ with rational coefficients in $H$. Both branches give the identity of rational functions
\[
 A_2(h_0)=\frac{B_j}{A_j^2(h_0-h_j)^2}.
\]
Consequently $h_1=h_2=h_*$ and $B_j=C A_j^2$ for a common $C\ne0$. On a general $f=a$ fiber, the zero-root point at vertex $j$ has $H$ limit $h_j$: solving $f=a$ gives $\eta=-\omega P_1(0)/P_0'(0)+O(\omega^2)$. These two distinct points both lie over $h_*$ and, since $H$ has degree two, both have local degree one. The only finite pole of $F(a,H)$ is therefore $h_*$ and its order is exactly two. A coefficient pole at any other finite value, or one of larger order at $h_*$, cannot cancel identically for general $a$ (the coefficients are polynomial in $a$). With $Z=H-h_*$, we obtain the polynomial identity
\[
 Z^2 g=Cf^2+B(H)f+D(H),\qquad B,D\in\mathbb C[H].
\]

In the joint analytic branch expansion put $h_0=h_*+s\tau$, where $s\in\mathbb C$ is arbitrary. Taking $\tau\to0$ gives $f\to A_js+b_j(h_*)$ and $Z^2g\to B_js^2$. Substitution in the identity gives for all $s$
\[
 C(A_js+b_j(h_*))^2+B(h_*)(A_js+b_j(h_*))+D(h_*)=C A_j^2s^2.
\]
Since $A_j\ne0$, this proves $Cf^2+B(h_*)f+D(h_*)=C(f-a_*)^2$ as a polynomial in $f$, with the same $a_*=b_j(h_*)$ for both branches. Each irreducible component of $Z=0$ lies in the smooth $f=a_*$ fiber. The restriction of $g$ to it is nonconstant by the nonzero Jacobian, so has a pole on its projective normalization. The complete branch count on the special level shows that each such pole is at one of the two $E$ arcs. On each arc the defining polynomial $H-h_*$ has a simple $y$ root for large $w$ by the implicit-function theorem and $H_0'(0)\ne0$. A multiple component of $Z=0$ would make its $y$ root multiple on that arc; thus every component occurs with multiplicity one. Since all are components of $f-a_*$, this proves $Z\mid f-a_*$. Define $U=(f-a_*)/Z\in\mathbb C[x,y]$.

Expanding the identity gives $Z^2g=CZ^2U^2+B_1(H)ZU+D_1(H)$, with $B_1(h_*)=D_1(h_*)=0$. Thus $B_1$ is divisible by $H-h_*$ and $D_1(H)$ by $Z^2$ in the coordinate ring. If $D_1$ had a simple zero at $h_*$, division by $Z$ would give a polynomial equal to a nonzero constant modulo the proper ideal $(Z)$, a contradiction. Hence $D_1$ is divisible by $(H-h_*)^2$ as a univariate polynomial. In particular
\[
 f=a_*+ZU,\quad g=CU^2+b(Z)U+d(Z),\qquad b,d\in\mathbb C[Z].
\]
The Jacobian in coordinates $Z,U$ is
\[
 2CU^2+(b-Zb')U-Zd'.
\]
It is nonconstant since $C\ne0$ and $Z,U$ are algebraically independent (otherwise $f,g$ would be dependent). Multiplying by the polynomial Jacobian of $Z,U$ in the original coordinates cannot give a nonzero constant. This excludes $e=2$ for $2E$ and completes the two-E factor argument under the imported geometric hypotheses.


\textbf{Proposition 8.3 (conditional).} Under the hypotheses of Theorem 1.1, including the imported final-chart and two-weight expansion results used above, there is no complex plane Keller map of geometric degree 12. The 22 shapes are exhaustive by Table 5; separation and the local order calculations justify the genus bounds and the block allocations. The sole residual birational pair is excluded by the jet calculation, and the allocation and factor arguments exclude every remaining nonbirational case. \hfill$\square$

\subsection*{8.5. Degree 14: the proper quadratic intermediate field}
All twelve shapes have strict birational contradictions (Table 7). Their relaxed model has 126 terminal pairs, compared with 121 in the earlier tighter profile model. Neither count purports to count geometric realizations. If $e>1$, because $h\le4$ and $e\mid\gcd(14,h)$, necessarily $e=2$. For $h=2$ the rational composition obstruction is relevant; $h=4$ gives the proper intermediate field. The following local calculation treats the eight other shapes; the four proper quadratic cases are then resolved by the mixed-subtree argument.

\paragraph{Separation for the other eight degree-14 shapes.}
Use $Z_5=(2,3,1,5,3)$ (to distinguish it from the later function $Z=H-h_B$) with $z=8/5$, and the labels $E,F,F_2$ from degree 12. All poles outside the four mixed shapes have $t=1$ except $F_2$. Singleton shapes satisfy Section 6.1 since $s\le\alpha+\beta$. In each repeated $s=1$ pair in Table 7, a zero edge at a merge forces $i=\alpha$ and its sibling is a direct identical pole, impossible. For $E+2F$ or $E+F_2$, every zero edge likewise has direct siblings at $i=3$ and multiplicities one. Their states are $z_E=3,z_F=2,z_{F_2}=4$: no two equal states can have unequal edge factors, and the unequal values 3 and 2, or 3 and 4, cannot be matched by an integer $\nu\ge2$. This excludes zero edges at any proper merge as well. The sole failing nonzero gap at $F_2$ would give $3K-14=1$, $K=5$ and $\rho=1/5$, impossible by Lemma 8.1. Thus these seven shapes have separation.

For $B+Z_5$, a failing zero $B$ at $q=2$ sees the direct $Z_5$ with $q=5$, impossible because $8/5<3\nu/2$. At $q=1$ its sibling has $J\le4$, at most one split with $q=5,i=2,a/M=2$ (the alternative $q=1$ has $i=10$). From $q>\rho$ and $\rho\le2$ its $K/\varepsilon\le(8/5)/(1-2/5)=8/3$. Thus its $z<3$, including the seed, impossible. Zero $Z_5$ at $q=5$ sees direct $B$ at $q=2$; solving $K-\gamma/2=3/2$, $K-\gamma/5=8\nu/5$ gives $K=(8\nu-3)/3$ and $V=3-3/\nu\ge1$. For $q=1$ a failing positive $3K/\nu-5$ requires $\nu\ge4$ (at $\nu=3$ the gap is integral, and at $\nu=2$ coprimality makes $K$ odd). The $B$ sibling with $J\le10$ must therefore have $z\ge32/5$.

Such a $B$-arm has at most one split: its first predecessor cannot have $J=4$. Indeed $q=1$ gives $i=4,J\ge8$, while $q=2,i=2,J=4$ forces $a/M=2$ and odd $b/M\ge3$, hence $\rho\le2/3$. There are no sides, so the sole descending orbit is nonzero, $a=2\nu$; $M\le2$ from $b\equiv1\bmod\nu$, and $a/M=2$ forces $\nu=2,M=2$ (the $\nu=1$ case is not a true split). This contradicts odd $b$. Every predecessor has even $J$, hence $J\ge6$, and a second would have $J\ge12$. For its one split with $q=1$, (A6) gives $M=1,a=\nu$, $i=4$ and the unary recurrence does not increase $z$. For $q=2$, $i=2$, $a'=a/M\le5$. If $\rho\le1$, the edge gives $K/\varepsilon\le3$. Otherwise $1<\rho<2$ and the coprime reduced ratios are $3/2,4/3,5/3,5/4$. Except for $5/3$, $K/\varepsilon\le6$; for $5/3$ it equals 9. Zero attachment with $\nu>1$ contradicts coprimality, and nonzero attachment with $\nu\ge2$ gives $z<9/2$. If $\nu=1$, all side roots are simple, so $a-1\le b$ contradicts $(a,b)=(5M,3M)$. In all cases $z<32/5$, as also for the seed. This proves separation for $B+Z_5$ and completes the eight shapes.

\paragraph{Exact degree-14 pole orders and distinct ratios.}
Apart from $Z_5$, every degree-14 vertex has $\nu>s$ except $A_0$; the local order argument of Section 8.4 applies without change. For $Z_5$, normalize $P_0=x^{10}+ax^7+bx^4+cx$ and $H_0=x^5+ax^2/2$. Simplicity requires $c\ne0$. Taking $R_0=[P_0^{3/2}]_+$ and comparing the nonconstant coefficients of $2P_0R_0'-3P_0'R_0$ gives
\[
\begin{split}
 7a^6-60a^4b+96a^3c+144a^2b^2-384abc-64b^3+384c^2&=0,\\
 2a^5b+a^4c-16a^3b^2+24a^2bc+32ab^3+32ac^2-112b^2c&=0.
\end{split}
\]
At $a=0$ these equations force $b=c=0$. Normalize $a=1$ by scaling $x$. Their resultant in $c$ is a nonzero multiple of $(4b-1)^6(12b-5)$. For $b=1/4$ they force $c=0$, and at $b=5/12$ their common root is $c=1/18$. Thus $P_0=xp(x^3)$ with $p(z)=z^3+z^2+5z/12+1/18$. Since $p(0)p(-1/2)\ne0$, the three nonzero root orbits have full simple $H$ poles. For $R_0=r(x^3)$ the normalized values of $g/(c_0H^3)$ are the roots of the resultant of $p(z)$ and $r(z)-v z^2(z+1/2)^3$, proportional to $512v^3+624v^2+24v+1$. These three roots are distinct and not $-1/8$, as checked by \texttt{pole\_slopes.py}. At $B,B'$ the normalized leading pair is $P_0=x^4-x$, $H_0=x^2$, and $R_0=x^6-3x^3/2+3/8$, giving ratio $-1/8$ at the nonzero orbit. Hence no block of size two with equal ratios can group the four simple $H$ poles in $B+Z_5$. This establishes all local inputs to the degree-14 block enumeration of Section 8.4.2.


Use $A=(2,3,1,1,2)$, $A_0=(2,3,1,1,1)$, $B=(2,3,1,2,3)$ and $B'=(2,3,2,2,3)$ throughout the remaining mixed-case argument. The four multisets are $A_0+B'$, $A_0+2B$, $2A+B'$ and $2A+2B$.

\subsubsection*{8.5.1. Strict separation in the four mixed shapes}
We prove the strict inequality $V_G=\kappa_G(u_G-u_F)>t_G$ on the last split edge of each pole $G$, for the four shapes under discussion. Use the edge rule (A8), $V_G=\nu_G K/\varepsilon-K_G$, $K-\gamma/q=\varepsilon z_G$. The leaf values $(j,M,z)$ are $(2,1,2)$ at $A$, $(2,1,4)$ at $A_0$, $(4,2,3/2)$ at $B$, and $(4,2,3)$ at $B'$. For any nonpole split Lemma 8.1 gives $J=j/M\ge2i\ge4$, since $i$ is at least the index two of each pole subtree by (A9). In particular, at a split of index $i=2$ every child must be a direct pole.

For nonzero edges the gaps are positive integers. At $A,A_0,B,B'$ the only possible positive gaps not exceeding $t_G$ are respectively $1,1,1,2$, forcing $K=3,6,2,4$. At $A$ and $A_0$ the recurrence ($q=1$) then forces $a/b=1/3$. At $B$, $z_B=3/2$ and $K=2$ give $\gamma=q/2$, hence $a/b=q/4$; $q$ is one or two and $\gamma$ is integral. At $B'$ the same ratio $q/4$ follows from $\gamma=q$ and $K=4$. All are reciprocals of integers, which would give $M=a$, forbidden by Lemma 8.1.

A zero edge into $A$ or $A_0$ has $q=1,i=2$, hence all its siblings are direct poles. An $A$-type sibling has the same $z$ and $q$ when there are two $A$ leaves, making different $\varepsilon$ impossible. Any $B$-type sibling has $q=2$, so its nonzero-edge recurrence would require $z_{B\text{-type}}>\nu z_{A\text{-type}}\ge4$, contrary to $z_{B\text{-type}}\le3$. Thus $A$-type poles always attach nonzero; this argument applies also to a proper subtree, not merely the whole shape.

For a zero edge into $B$ or $B'$ with $q=2$, again $i=2$ and all siblings are direct poles. A sibling of the same $B$ type with $q=2$ is impossible since its equal $z$ would require equal $\varepsilon$. There must therefore be a direct $A$-type sibling with $z_A=2$ or $4$ and $q=1$. Set $t=1$ for $B$ and $t=2$ for $B'$. The two recurrences yield $K=3t\nu-z_A$, and
\[
 V_G=3K/\nu-5t=4t-3z_A/\nu.
\]
Positivity and $V_G\le t$ force $3z_A/(4t)<\nu\le z_A/t$. For $t=1,z_A=2$ the only integer is $\nu=2,K=4$; for $t=1,z_A=4$ it is $\nu=4,K=8$; for $t=2,z_A=2$ there is none with $\nu\ge2$; for $t=2,z_A=4$ it is $\nu=2,K=8$. Each nonempty candidate violates $\gcd(K,\nu)=1$.

Finally suppose a zero $B$-type edge has $q=1$, so $i=4$. Any sibling subtree must have $J\le4$. If it has a nonpole root split, its $i_{\rm child}$ can only be two by $J\ge2i_{\rm child}$ and the lower bound two from the leaf indices. Then $J=4$, $M=a/2$, and all of its children are direct poles, by the preceding index-two argument. Write its ratio $a/b=2/b_1$ with $b_1$ odd. A direct $A$ leaf can only attach nonzero, as proved above, so if such a leaf is present $b_1\ge3$ and $K=z_A/(1-2/b_1)\le3z_A$.

For the current outer edge of type $B'$ there are only $A$-type siblings; for a current outer edge of type $B$ the siblings can include at most one other $B$, never $B'$. The following bounds cover every sibling at index at most four. A single $A$ or $A_0$ arm with a split would have $M=1$, $a=\nu=2$ by (A6), and $K-z_A=\nu z_A/(1+\nu(E-1))$ with $E=(b-1)/\nu\ge1$. For $E=1$ the integer $K=3z_A$ is even; for $E\ge2$ the formula $K=z_A(1+2E)/(1+2(E-1))$ implies $K-z_A$ is even if integral, so again $K$ is even. Both contradict coprimality. A pair of direct $A$ leaves has both edges nonzero; if $\nu\ge2$, then $z_{\rm child}<K/\nu\le3$. If $\nu=1$, the equation $K=2b/(b-2)$ with $b>2$ odd gives $b=3,K=6$, so $z_{\rm child}=4$. If the sibling contains an $A$ type and a $B$, the $A$ edge is nonzero, and $B$ (with $q=2$) must be zero since $3/2<z_A$. The recurrence gives $K=3\nu-z_A$, whence $z_{\rm child}<3$. A single-$B$ arm with index at most four has $i_{\rm child}=2,q=2$ and $a/b=2/b_1$ with odd $b_1\ge3$ by $q>a/b$; therefore $K/\varepsilon=(3/2)/(1-1/b_1)\le9/4$ and $z_{\rm child}<9/4$. Direct siblings themselves have $z\le4$. These cases exhaust the subtrees because no further inner splits have index two.

There is at least one sibling for a zero $q=1$ edge by (A6). Its nonzero recurrence gives $z_{\rm child}=K-\gamma/q_{\rm child}\ge K-\gamma=\nu z_G$, hence $\nu z_G\le4$. For $B'$ this is impossible, and for $B$ it implies $\nu=2$. In the latter case $K$ is odd and $3K/2-5>0$ forces $K\ge5$, so $V_G\ge5/2>1$. This proves strict separation at every pole of all four shapes without a search bound.

The common two-jet argument in Section 8.4 applies by the strict inequalities just proved.

\subsubsection*{8.5.2. Local branches on the general $H$ level}
We make explicit the local branch calculation needed by the trace and norm argument. Use the strict contour separation and the two-jet cancellation at the $A$ charts established above under the imported hypotheses. At an $A$ or $A_0$ chart one has $H_0\propto\eta-b$, $P_0(b)\ne0$, and $W_0=O(\omega^{-1})$, where $W_0=g-c_1f-3c_0fH/2+c_0H^3/2$. The root of $H=h$ through $b$ is unique by the implicit-function theorem. It has $f$-pole order one for $A$ (stabilizer two), or two for $A_0$ (stabilizer one). In the $A$ case $W_0$ is bounded because its polar order is at most one in $\omega$ and the actual local parameter is $\omega^2$.

At either $B$ or $B'$ use the monic pole normalization $P_0=\eta^4-c\eta$, $H_0=\lambda\eta^2$, with $c\lambda\ne0$, and $R_0(0)\ne0$. Write
\[
 f=\omega^{-2t}P(\omega,\eta),\quad H=\omega^{-t}\mathcal H(\omega,\eta),\quad g=\omega^{-3t}R(\omega,\eta),\qquad t=1,2.
\]
Let $\kappa$ be the common denominator of the chart and $\kappa_0=\kappa/3$ that of its truncation. The continuation $\omega\mapsto\zeta\omega$ fixes $w=\omega^{-\kappa}$ and the truncation. It takes $\eta$ to a primitive cubic character multiple of $\eta$, as in [J, Lemma 3.1]. Since $f=\omega^{-2t}P$ is invariant, $P_0$ transforms by $\zeta^{2t}$. The coefficient of its nonzero linear term therefore identifies the character as $\eta\mapsto\zeta^{2t}\eta$. Thus the local stabilizer acts by $(\omega,\eta)\mapsto(\zeta\omega,\zeta^{2t}\eta)$. Thus a monomial $\omega^k\eta^j$ in $P$ has $k+2tj\equiv2t\pmod3$, and one in $\mathcal H$ has $k+2tj\equiv t\pmod3$. These congruences give all terms needed near $\eta=0$ without a bound on the remaining Taylor coefficients.

For $t=1$, write $\omega=u^2,\eta=u z$. The normalized equation $\mathcal H=h\omega$ divided by $u^2$ has leading equation $\lambda z^2+h_1-h=0$, where $h_1=\mathcal H_1(0)$. For general $h$ its two roots are distinct and nonzero, giving convergent expansions in $u$. The least term in $P$ is $-cuz$ (the constant term of $P_1$ vanishes by symmetry). Therefore $f$ has order $-3$ in $u$ and $g$ order $-6$. The substitution $(u,z)\mapsto(-u,-z)$ leaves $(\omega,\eta)$ fixed and exchanges the two solutions. The order-three action lifts as $(u,z)\mapsto(\zeta^2u,z)$, since $(\zeta^2u)^2=\zeta u^2$ and $\eta=uz$ transforms by $\zeta^2$. It preserves each implicit solution $z(u)$ by uniqueness. Thus, on either solution the invariant local parameter for the order-three action is $u^3$; the other solution describes the same branch through the sign substitution. This quotient calculation gives pole orders one and two, under the standard Newton--Puiseux identification of a branch with the orbit of its convergent expansions. The invariant Laurent field is $\mathbb C((u))^{\mu_3}=\mathbb C((u^3))$ because the action on $u$ has exact order three. Each $B$ vertex contributes one such point.

For $t=2$, put $\eta=\omega z$. The normalized equation divided by $\omega^2$ has leading quadratic $\lambda z^2+d_1z+d_2-h=0$. Indeed the constant term of $\mathcal H_1$ vanishes, and its first possible term is linear in $\eta$. For general $h$ the roots are distinct and neither is a root of the affine expression $-cz+P_1(0)$. The implicit-function theorem gives two convergent branches, on which $f$ has order $-3$ and $g$ order $-6$ in $\omega$. The stabilizer preserves each branch since $\eta/\omega$ is invariant; the parameter $\omega^3$ gives pole orders one and two at each branch. Thus $B'$ contributes two points. At all these $B$-type points, $W_0$ has a double pole, since the subtracted terms have at most a simple pole for fixed $H=h$.

\paragraph{Exhaustion of the $H$-level branches.} The common root count in Section 8.4 accounts for every branch, including on the special level $h=h_B$. The general $H$ fiber therefore has degrees four and six for $f,g$, including all its components. Consequently $[\mathbb C(x,y):\mathbb C(f,H)]=4$, $[\mathbb C(x,y):\mathbb C(g,H)]=6$, and the corresponding degrees in $L$ are two and three. The algebraic closure of $\mathbb C(H)$ in $L$ has degree dividing both two and three, hence degree one; in characteristic zero the generic quotient $H$ fiber is geometrically integral. The degree-two involution fixes $f,H,g,W_0$ and cannot interchange $A$ and $B$ points, since the ratio $g/f^2$ tends to zero at the former and a nonzero value at the latter. It exchanges the two simple $f$ poles on the $B$ side (a simple pole of an invariant function cannot occur at a ramification point). On the $A$ side it exchanges the two simple poles, or fixes the unique double pole for $A_0$. In the latter case the possible order-one pole of $W_0$ is excluded by invariance at that ramification point.

Finally, in an $A$-type chart write $W_0=\omega^{-1}L(\eta)+M(\eta)+O(\omega)$. Boundedness on the generic $H=h$ arc forces $L(b)=0$. The implicit root is $\eta=b+\omega(h-\mathcal H_1(b))/\mathcal H_0'(b)+O(\omega^2)$, so its limiting $W_0$ is affine in $h$. The limits at the two $A$ points, when present, coincide by invariance. Subtract this affine function $\ell(H)$ to obtain $W$ vanishing at the $A$ quotient point. The quotient has two simple $f$ poles, one at $A$ where $W$ vanishes and one at $B$ where $W$ has a double pole. These are the local conclusions used in the following trace and norm argument. This calculation assumes the imported exact pole charts, their stabilizer, the strict separation inequalities, the final-group expansions and the $A$-chart two-jet cancellation; it does not assume a genus-one quotient in advance.


\subsubsection*{8.5.3. Trace and norm: a reduced list of local hypotheses}
The constant leading coefficient in the quadratic relation can be derived from the two pole-chart weights; it need not be a separate assertion about the asymptotic roots of a specialized $B'$ chart. Here is the argument. Use the local $H$-level results just established: after subtracting the affine limiting value at the $A$ point, $W$ has a zero at the $A$ point of the general quotient $H$ fiber and a double pole at its $B$ point; both are simple $f$ poles and all other points have finite $f,W$. On the general quotient $f$ fiber there is exactly one finite-$H$ pole of $W$, simple, above $H=h_B$, and there are no other finite-$H$ poles. The pole allocation in Section 8.4.2 gives the latter statement once the common finite limit $h_B$ is established. This limit is independent of the general $f$ value: at a zero $P$ root the implicit roots of $P(\omega,\eta)=a\omega^{2t}$ for distinct $a$ differ by $O(\omega^{2t})$, and $H=\omega^{-t}(H_0(\eta)+O(\omega))$ changes by $O(\omega^t)$. In the split $B+B$ case the two finite values agree because these poles belong to the same quotient point.

Let $T,N$ be trace and norm of $W$ in the quadratic extension $L/\mathbb C(f,H)$. At a generic fixed $H$, both are polynomials in $f$: on the normalization of the quotient fiber $W$ has no finite-$f$ pole. Its pole at one simple $f$ pole is double, while at the other it has a zero of order at least one. Hence $T$ has degree exactly two and $N$ has degree at most one in $f$. At a generic fixed $f$, both $T,N$ have at most a simple pole over $H=h_B$ and no other finite pole. This follows by summing the valuations for the norm and by the local conjugate expansions for the trace; a ramified point of index two with a simple pole cannot make either coefficient have a pole of order greater than one. Thus $A_1=-ZT,B_1=ZN$ are polynomials in $f,H$: the first specialization shows they are polynomials in $f$ with coefficients rational in $H$, and the second excludes every finite pole of those coefficients. The exact quadratic relation follows, with $\deg_f A_1=2$, $\deg_f B_1\le1$.

Use the local weights $\mathrm{wt}(f,H)=(2,1)$, normalized by $t$. In either pole chart a nonzero weighted-homogeneous polynomial in $f,H$ has nonzero leading substitution, since $P/H_0^2$ is nonconstant. At $A$ the leading pair satisfies $P-H_0^2=\text{nonzero constant}$ and $W$ has weight at most one; at $B$ the leading pair satisfies $P-H_0^2\propto\eta$, $H_0\propto\eta^2$, and $W$ has weight three with nonzero constant leading polynomial. Let $a=\mathrm{wt}(A_1)\ge4$. The relation at $A$ forces $\mathrm{wt}(B_1)\le\max(3,a+1)=a+1$. If $a>4$, the term $A_1 W$ at $B$ has weight $a+3>7$, strictly exceeding both other terms. This is impossible. Therefore $a=4$, and $\mathrm{wt}(B_1)\le5$. At $B$ the weight-seven terms give $A_{1,4}(P,H_0)=-H_0W_0$. Since $H_0$ is proportional to $(P-H_0^2)^2$ there, injectivity of leading substitution implies
\[
 A_{1,4}(f,H)=c_* (f-H^2)^2,\qquad c_*\ne0.
\]
In particular, $A_1$ has constant nonzero $f^2$ and $H^4$ coefficients. The relation is primitive over $\mathbb C[f,H]$ (any common factor must divide $Z$, which does not divide the $f^2$ coefficient), so irreducibility over the fraction field gives irreducibility of the polynomial relation. The discriminant has degrees $(4,8)$ and nonzero constant leading coefficients because $4ZB_1$ has lower degree in each variable. These are exactly the algebraic hypotheses used below. The $H$-level arc and two-jet calculations use the imported chart hypotheses; the weight argument eliminates the need for a separate leading-coefficient calculation involving $B'$ root ratios.


\subsubsection*{8.5.4. A square-factor lemma for the quadratic relation}
The following strengthens the discriminant step of the intermediate reduction. Assume the irreducible relation $R(f,g,H)=0$ constructed above, with $Z=H-h_B$, $W=g-Q(H)f-R_0(H)$, and coefficients $A_1,B_1\in\mathbb C[f,H]$. Assume the leading coefficients of $D=A_1^2-4ZB_1$ in each variable are nonzero constants, its degrees are $(4,8)$, and $A_1$ has nonzero constant $f^2$ coefficient. These are the preceding local weight conclusions; we do not assume smoothness of any quotient slice.

\textbf{Lemma.} $D$ has a nonconstant square factor.

\textit{Proof.} Let $R$ denote the corresponding polynomial in three independent formal variables. Since $J(f,g)$ is nonzero, differentiating the relation shows that at any affine point where $R_H(f,g,H)=0$, also $R_f(f,g,H)=R_g(f,g,H)=0$. If $D$ were squarefree, its plane singular locus $D=D_f=D_H=0$ would be finite: in characteristic zero, none of its irreducible factors divides both partial derivatives. At $Z\ne0$, the identity
\[
 4ZR=(2ZW+A_1)^2-D
\]
and the three vanished derivatives imply $2ZW+A_1=0$, $D=D_f=D_H=0$. At $Z=0$, the equation $R_g=0$ gives $A_1(f,h_B)=0$, a nonzero polynomial of degree two in $f$. Both cases restrict $(f,H)$ to a finite set. Moreover $R_H$ is monic of degree two in $g$, because the coefficient of $g^2$ in $R$ is $H-h_B$. Hence $g$ is restricted to a finite set as well. Every fiber of a Keller map is zero dimensional (a positive-dimensional fiber contradicts the invertible differential), so $R_H(f,g,H)$ has only finitely many affine zeros. It cannot vanish identically and, as a polynomial on $\mathbb C^2$, must be a nonzero constant $c$. The kernel of substitution into $\mathbb C[x,y]$ is the height-one prime ideal generated by $R$, by transcendence degree two and irreducibility. Thus $R\mid (R_H-c)$, impossible by $H$-degree unless $R_H=c$ as a formal polynomial, which contradicts its monic $g^2$ term. \hfill$\square$

Write $D=S_*^2D_0$ with $D_0$ squarefree. Because the leading coefficients are constant, no irreducible factor depends on just one of $f,H$. Since the quadratic relation is irreducible, $D$ is not a square. It follows from $\deg_fD=4$ that $\deg_fS_*=1$; its $f$-leading coefficient is constant, so normalize $S_*=f-s(H)$. Define $U=(2ZW+A_1)/S_*$. We have $U^2=D_0$, so $U$ is polynomial by integral closedness of $\mathbb C[x,y]$. In the $A$ chart the weighted leading part of the numerator is a nonzero constant in $\eta$ (the local $P-H_0^2$ is a nonzero constant); the leading part of $S_*$ divides it. If $\deg s>2$ the leading $H_0$ power is nonconstant; if $\deg s<2$ its leading $P$ is nonconstant. For $\deg s=2$ the leading part $P-s_2H_0^2$ is constant only when $s_2=1$. Hence $s(H)=H^2+s_1H+s_0$, as in the previous reduction. Now $D_0$ has $H$-degree four and is squarefree over $\mathbb C(f)$, so the quotient generic $f$ fiber has genus one. This argument replaces the earlier dependence on two genus-extremality comparisons.

\subsubsection*{8.5.5. The polynomial bracket and the exact ramification budget}
Write $S_*=f-s(H)$ as above and $D_0=a^2 f^2+b(H)f+d(H)$, where $a$ is the nonzero leading coefficient of $A_1$ in $f^2$. The quotient polynomial $D_0$ has weighted degree four and leading weighted part $a^2(f-H^2)^2$: this follows by dividing the leading weighted parts of $D$ and $S_*^2$. Put
\[
 V=U-af-b/(2a),\quad V'=U+af+b/(2a),\quad C(H)=d(H)-b(H)^2/(4a^2).
\]
Then $VV'=C(H)$ and $f=(V'-V-b/a)/(2a)$. The polynomial $C$ is nonzero, since otherwise $D_0$ is a square. At $H=h_B$, the identity $S_*^2D_0=A_1^2$ implies $D_0(f,h_B)$ is a square in $\mathbb C(f)$, hence a square polynomial (its degree two and nonzero leading coefficient do not drop). Therefore $C(h_B)=0$.

On the generic quotient $H$ fiber, at its $A$ point $f$ has a simple pole, $W$ vanishes and $U=(2ZW+A_1)/S_*$ has asymptotic $af$. At its $B$ point $W$ has a double pole and $U\sim-af$: the two conjugate values of $W$ have respectively a zero and a double pole, so the pole value is asymptotic to $-A_1/Z$. Thus $V'\sim 2af$ at $A$ and $V=C(H)/V'$ tends to zero. Use
\[
 2ZW=S_*V+S_*(af+b/(2a))-A_1.
\]
The limit of $S_*V$ at $A$ is $C(H)/(2a)$, and $W$ tends to zero. The last two terms form a polynomial in $f$ with coefficients in $\mathbb C(H)$. Since $f$ has a pole there, this polynomial must be independent of $f$ and equal to $-C(H)/(2a)$. Hence the exact identities are
\[
 A_1=S_*(af+b/(2a))+C(H)/(2a),\qquad
 W=-V(V+D_1(H))/(4aZ),\quad D_1=2as(H)+b(H)/a.
\]
In particular $D_1$ has degree at most one by the leading terms of $s,b$. These identities require no extra rational-parametrization assumption.

The function $J_0=\{H,V\}/V$ is polynomial: for any irreducible factor $P$ of $V$, the product $VV'=C(H)$ gives $P\mid H-h_0$ for some root $h_0$ of $C$. Writing $V=P^n v$ and $H-h_0=P^m u$ with units in the local ring, the bracket has order at least $n+m-1\ge n$. The product identity implies $\{H,V'\}=-J_0V'$ and $\{V',V\}=C'J_0$. Hence $\{f,H\}$ and $\{f,V\}$ are polynomial multiples of $J_0$ by the displayed expression for $f$. Differentiating $g=Q(H)f+R(H)+W(H,V)$, the only denominators in the coefficients divide $Z^2$, up to nonzero constants. The constant nonzero Keller determinant consequently gives $J_0\mid Z^2$ in $\mathbb C[x,y]$.

We check the geometric use of this divisibility. A component of $J_0=0$ lies in $Z=0$. If $V$ is nonzero there, $V'=0$ and $V=-D_1(h_B)$ from the cleared $W$ identity, so $f$ is constant there. If $V=0$ but $f$ is nonconstant, $V'$ is generically a unit along the component. Locally substitute $V=C(H)/V'$ into the formula for $W$; its $Z$ denominator cancels because $Z\mid C(H)$. Both $f,g$ are then rational expressions in $H,V'$ regular at the generic point of the component. Their Keller determinant would be divisible by $\{H,V'\}=-J_0V'$, a contradiction at that point. Thus every prime factor of $J_0$ divides some $f-a_i$.

The pole orders of $J_0$ can be computed without a global count of the roots of $J_0$ or a squarefreeness claim about that polynomial. Write $D_0=a^2f^2+b(H)f+d(H)$, with the sign of $a$ chosen as the leading coefficient of $A_1$ in $f^2$. The leading weighted part of $D_0$ is $a^2(f-H^2)^2$, so $b(H)$ has leading term $-2a^2H^2$. Since $U=(2ZW+A_1)/S_*$, its leading polynomial is $a(P_0-H_0^2)$ at $A$ and $-a(P_0-H_0^2)$ at $B$: at $A$ the $ZW$ term has smaller weight, while at $B$ the relation gives $H_0W_0=-A_{1,4}(P_0,H_0)$. Thus $V'=U+af+b/(2a)$ at $A$ has leading coefficient $2a(P_0-H_0^2)$, a nonzero constant in $\eta$, and $V=U-af-b/(2a)$ at $B$ has leading coefficient $-2a(P_0-H_0^2)$, a nonzero multiple of $\eta$. Both have pole weight $2t$.

In a pole chart $w=\omega^{-\kappa}$, $y=\phi(w)+\eta\omega^{\kappa u}$, the determinant of $(w,y)$ with respect to $(\omega,\eta)$ is $-\kappa\omega^{-5t-1}$, because $\kappa(1-u)=5t$. For $H=\omega^{-t}(H_0+O(\omega))$ and $X=\omega^{-2t}(X_0+O(\omega))$, the leading coefficient of $\{H,X\}/X$ at exponent $4t$ is therefore a nonzero scalar multiple of
\[
 \frac{H_0X_0'-2H_0'X_0}{X_0}.
\]
Use $X=V'$ and $J_0=-\{H,V'\}/V'$ at $A$, and $X=V$ and $J_0=\{H,V\}/V$ at $B$. The resulting coefficient is a nonzero constant at $A$ (where $H_0$ is linear and $X_0$ constant) and a nonzero multiple of $\eta$ at $B$ (where $H_0\propto\eta^2$ and $X_0\propto\eta$). Since $J_0$ is polynomial, its substitution is Laurent polynomial in $\omega$ with polynomial coefficients in $\eta$; the rational leading-coefficient calculation proves that $\omega^{-4t}J_0$ is regular in the chart, with the stated leading polynomial.

At an $A$ point or a nonzero $P_0$ root of a $B$ chart the leading coefficient does not vanish. At the zero $P_0$ root of a $B$ chart the leading coefficient has a simple zero: the equation $\omega^{-4t}J_0=0$ has a unique local analytic root $\eta_J(\omega)$ through zero. As every irreducible factor of $J_0$ lies in a fixed $f$ fiber, $f(\omega,\eta_J(\omega))=a_i$ for some constant $a_i$. For a generic $a_*\ne a_i$, compare with the simple root $\eta_f(\omega)$ through zero satisfying $P(\omega,\eta_f)=a_*\omega^{2t}$. Subtraction of the two equations, with $P_0'(0)\ne0$, gives
\[
 \eta_f-\eta_J=\frac{a_*-a_i}{P_0'(0)}\omega^{2t}+O(\omega^{2t+1}).
\]
The simple zero of $\omega^{-4t}J_0$ implies that its value on this generic root also has exact order $2t$. Consequently $J_0$ has order $6t$ in $\omega$ at the zero root, and order $4t$ at a nonzero root. The stabilizer is order three at the zero root, so the order downstairs is $2t$; at the nonzero root orbit it is $4t$. The $A$ contribution is eight in either allocation ($A_0$ has two roots of order four, or two $A$ vertices have one point each of order four). The $B$ contribution is twelve (two $B$ vertices with orders four and two each, or one $B'$ vertex with orders eight and four). This proves exactly twenty forced zeros with multiplicity, using only the local charts and the proved vertical support of $J_0$.

For clarity the ramification budget can be computed directly downstairs. On the genus-one quotient of the generic $f$ fiber the function $g$ has degree seven and three poles of orders $3,3,1$. Riemann--Hurwitz gives total ramification fourteen there, and the poles contribute $(3-1)+(3-1)+(1-1)=4$. Hence the nonpole ramification sum is ten. For the double cover $\pi$ and a point $Q$ downstairs with $g$ ramification index $m$, the sum over its preimages of $(e_P(\pi)m-1)-(e_P(\pi)-1)$ is $2(m-1)$. The corresponding upstairs nonpole sum, with fixed-point contributions subtracted, is thus exactly twenty. This derivation requires no bound on the genus upstairs.

At a nonpole boundary point over a general $f$ value, take a smooth proper model of the rational surface over the $f$-line after resolving the pencil and the relevant functions. A horizontal boundary branch is generically unramified over the $f$-line in characteristic zero, and we discard the finitely many exceptional values, including crossings of boundary components. Thus local analytic coordinates $(f,\tau)$ are available along that branch. The functions $H,V,V'$ are regular near such a point: $H$ is finite there by the approximate-root estimate, and $U^2=D_0(f,H)$ with $V,V'$ polynomial in $U,f,H$ gives finiteness on the normal local model. Write $g=g_0(f)+c(f)\tau^\mu+\cdots$ with $c\ne0$. Using $\{f,g\}$ constant gives
\[
 J_0=\frac{\{f,g\}}{g_\tau}\frac{H_f V_\tau-H_\tau V_f}{V}.
\]
If $V$ is a unit, the numerator is regular. Otherwise $VV'=C(H)$ gives constant limiting $H=h_0$ and one can write $H-h_0=\tau^r u$, $V=\tau^v v_0$ with units, $r,v>0$. The numerator divided by $V$ has order at least $r-1\ge0$. Thus the pole order of $J_0$ is at most $\mu-1$. The bracket is preserved by the birational involution: applying the rational chain rule to its fixed functions $f,g$ and their nonzero constant bracket shows that its Jacobian determinant is one. Since $H,V$ are fixed, $J_0$ is invariant. At an involution-fixed point its pole order is therefore even (orders of pullbacks are twice the quotient orders), as is $\mu$. The upper bound becomes $\mu-2$. Summing gives a pole-order bound twenty, already attained by the twenty forced zeros. Consequently no nonpole point is a zero of $J_0$. This is the precise equality needed for the negative subtree argument.

\subsubsection*{8.5.6. The additive subtree budget}
For a pre-pole split $F$, write $j$ for its number of $f$ roots, $n$ for its number of $J_0$ roots, $M_f=\kappa m_f=i\gamma$, $M_J=\kappa m_J$, and $T=(jM_J-nM_f)/\nu$. Since each root of $J_0$ is on a fixed $f=a_i$ fiber, evaluating $f-a_*$ on it gives the nonzero constant $a_i-a_*$. Product expansion of $J_0$ along all generic $f$ roots in the group therefore subtracts exactly $n m_f$ from the total exponent $j m_J$: the sum of the later separation-height losses for each $J_0$ root is $m_f$. Multiplication by the number $\kappa/\nu$ of conjugate groups gives $T$. In particular $T$ is the sum of pole orders of $J_0$ minus zero orders at final points on the generic $f$ fiber. A side orbit of multiplicity $q_s$ with $n_s$ such roots contributes
\[
 P_s=\frac{i q_s M_J-n_s i\gamma}{\varepsilon_s}\ge0,
 \qquad \varepsilon_s=1\text{ or }\nu.
\]
It is a multiple of $i$ if nonzero direction ($\varepsilon_s=1$). The total side contribution is at most twenty. For an edge from $F$ into $G$, using $j_G=iq$ and continuity of both weights gives
\[
 M_J(F)=\frac{n_G\gamma}{q}+\frac{\varepsilon T_G}{j_G}.
\]
After multiplication by $q$, a nonzero attachment implies $i\mid T_G$. The initial values are $T_A=-4$, $T_{A_0}=-8$, $T_B=-6$. Along descendants the unnormalized weight $m_J$ is nonincreasing. A negative-weight split has no nonpole descendant, since such a point would be a zero of $J_0$, contrary to the equality just proved. Following the $A$ path backwards until a root of $J_0$ first joins therefore gives a side-free mixed negative subtree, as in the four local proofs.

For $A_0+B'$ the sole possible minimal mixed negative merge in the previously derived classification has $(\nu,K,\gamma,a,b)=(3,14,10,5,7)$. It has $M=1$ and already contains both pole vertices. It is the first merge from the base and so violates (A6), which requires $M\ge2$ there. The previous long unary-continuation argument is unnecessary in this case. For $2A+B'$ the classification has no mixed negative merge. The following subsections give the detailed arithmetic classifications, including the unbounded unary arguments and the finite B-arm checks. They remain conditional on the preceding local and geometric inputs.


\subsubsection*{8.5.7. Negative mixed merges: unbounded parameter restrictions}
We continue with the additive budget and assume the imported split rules. Write $z=\Delta/j$, $M=\gcd(a,b)$, $a=\sum_r\varepsilon_r' q_r$ with nonzero orbit size $\nu$ and zero orbit size one, and $b=1+\nu E$. For an edge into $G$ the two normalized relations are
\[
 K-\gamma/q=\varepsilon z_G,\qquad
 M_J(F)=\frac{\varepsilon}{\nu_G}(M_J(G)+n_G V_G),
 \quad V_G=\nu_GK/\varepsilon-K_G>0.
\]
Every negative subtree is side-free, and a side-free unary predecessor is nonzero with $\nu\ge2$. If $M_G=1$ it has $q=1$, $M=1$, and
\[
 K=z_G\frac{1+\nu E}{1+\nu(E-1)},\qquad
 z_F=\frac{z_GE}{1+\nu(E-1)}.
\]
For $z_G=2$ only $E=1$, odd $\nu$, is possible; for $z_G=4$ the only additional case is $(\nu,E,K)=(3,2,7)$ with $z_F=2$. To see this, for $E\ge2$ use $z_G<K<2z_G$ and $\nu\mid K-z_G$. For $z_G=2$ this is impossible; for $z_G=4$ it reduces to $K=6,\nu=2$ (not coprime) or $K=7,\nu=3,E=2$. This covers unbounded $\nu,E$, not a numerical scan.

For a negative single $A$ or $A_0$ arm the first predecessor has $M_J=-2$ or $-4$ and odd $\nu\ge3$. A second nonzero negative edge cannot preserve integrality, so such an arm can only attach zero at a merge, with $j/M\ge6$. A pure negative $A+A$ merge must have two direct $A$ children: one zero arm would force $i\ge6$ whereas a direct child forces $i=2$, and two zero arms cannot occur. Direct children must both be nonzero by equality of $M_J$. Then $i=2,a=2\nu,K-\gamma=2,M_J=-2,M\mid2$. A subsequent nonzero attachment requires $\nu\mid2$. At $\nu=1$ the possibilities reduce to $b=3,K=6,M=1,z=4$ (use $M<a$); at $\nu=2$ the odd $K$ and $b=4+8/(K-2)$ would give $b=12$, violating the congruence. A merge with $\nu\ge3$ has index $j/M\ge6$, and the extra unary ancestors of the $\nu=1$ state have index at least twelve. Hence the only pure $A+A$ state eligible for attachment alongside a direct $B$-type pole is the $\nu=1,z=4,i=4$ state.

A $B$ pole has $(z,j,M,K_G,\nu_G,n_G,M_J)=(3/2,4,2,5,3,1,-4)$. Nonzero attachment gives $V=3K-5\ge4$: the smaller positive value one forces $K=2$, $b/a=4/q$ with $q=1$ or $2$, contrary to $M<a$. Its propagated weight is nonnegative, so $B$ must attach directly and zero in a negative subtree. For $B'$ the corresponding data are $(3,4,2,10,3,1,-8)$. A nonzero gap of two would force $K=4$, $b/a=4/q$ and $M=a$ again. A negative nonzero predecessor needs $V=5,K=5,M_J=-1$. If unary it has $a=\nu q,b=5\nu/2$, so $\nu=2,b=5,j=8,M=1,z=2,n=2$. It cannot have a further nonzero negative attachment, and its zero index eight is incompatible with the eligible nonzero $A$ children of index two or four. For direct $B'$ nonzero attachment the only negative value is $-1$, incompatible with any eligible $A$ child (values $-2,-4$ or their negative zero multiples). Thus $B'$ likewise is direct and zero in a minimal mixed negative subtree.

There is exactly one zero $B$-type child, and the eligible $A+A$ state of index four cannot meet it, since equality of the two $q=1$ recurrences would require $4=\nu z_G$ for $z_G=3/2$ or $3$, impossible. All remaining children are direct $A$ types. With $s=1$ for $B$, $s=2$ for $B'$, $z_A=2$ or $4$, and $c_A=1$ or $2$ direct $A$ children, the two recurrences give
\[
 i=2,\quad K=3s\nu-z_A,\quad \gamma=3s\nu-2z_A,\quad
 a=c_A\nu+2,\quad b=a+\frac{az_A}{3s\nu-2z_A}.
\]
Positivity of the last gap requires $3K>5s\nu$, and $b\equiv1\pmod\nu$. We also impose $\gcd(K,\nu)=1$ from Lemma 3.2. In particular, the candidate $A+B\prime$ with $(\nu,K,\gamma,a,b)=(2,10,8,4,5)$ is excluded by $\gcd(10,2)=2$. For $\nu\ge6$ one has $1<b-c_A\nu<\nu+1$ in all relevant cases, since the relevant pairs $(c_A,z_A)$ are $(1,2),(2,2),(1,4)$ and direct substitution gives the strict inequality already at $\nu=6$ and thereafter. Checking $2\le\nu\le5$ leaves precisely
\[
\begin{array}{c|rrrrrr}
\text{merge}&\nu&K&\gamma&a&b&T\\\hline
 A+B&3&7&5&5&7&-10\\
 A_0+B&5&11&7&7&11&-14\\
 A_0+B'&3&14&10&5&7&-20
\end{array}
\]
(The last $T$ follows from $T_{A_0}+T_{B'}=-8-12$.) No $A+B'$ or two-direct-$A$ mixed merge exists. Thus the $2A+B'$ shape is impossible. For $A_0+B'$ the sole merge is the first merge from the base, yet $M=1$, violating (A6).

For $2A+2B$ both $A$ paths must meet a $B$ in a negative subtree. The first $A+B$ merge has $M_J=-2,\nu=3,M=1,j=10,z=2$. It cannot attach nonzero to a negative predecessor because $(-2+V)/3$ is never a negative integer when $V>0$. It could only attach zero with index ten, which cannot meet a remaining direct $A$ or any nonzero negative $A$ arm; a remaining $B$ also needs the zero direction. Hence the two $A+B$ negative merges are disjoint. Their unary ancestors are side-free with $M=1,z=2$, and $T=-10$. At the top merge at least one is nonzero, so $i\mid10$; both have $q=1$ and $i=j\ge10$, forcing no unary ancestors. Both children are nonzero, since their equal $z$ and $q$ force equal $\varepsilon$. At this first merge from the base $M\ge2$, and $M\mid2$, hence $M=2$. Solving
\[
 K=2+\frac{4\nu}{1+\nu(E-2)}
\]
with $b$ even gives $\nu,E$ odd, $\nu\ge3,E\ge3$. For $E=3$ integrality forces $\nu=3,K=5$; for $E\ge5$, $2<K<10/3$, and $K=3$ would force $\nu\mid1$. The sole top state has $(j,M,z,n,T)=(60,2,3/2,6,-20)$. It is not terminal. A unary predecessor with $q=1$ is impossible by $K-\gamma=3/2$; with $q=2$ a nonzero predecessor would require $30\mid20$. In a zero predecessor $\gamma=2K-3\nu>K>3\nu$, and $M_J=3\gamma-\nu/3$. Here $\rho=\gamma/K<2$, so each side multiplicity is one. Every nonzero side contributes a nonnegative multiple of thirty, so must contribute zero by the budget twenty. This would force $\gamma\mid M_J$, impossible since $0<\nu/3<\gamma$. Thus no predecessor exists.

For $A_0+2B$, the $A_0+B$ merge has $j=14,M=1,z=2,n=1,T=-14,\nu=5$. Its unary ancestors retain $M=1,z=2$, and $T=-14$. The integer $M_J-(n/j)M_f$ starts at $-5$ and is divided by the child $\nu$ along each such nonzero unary step; after one step it is $-1$, so no second step is possible. Let $m=1$ or the unary multiplier, giving $j=14m,n=m$. At the outer merge $q=1$ for this mixed child, so there are no sides and $i=14m$. The separate $B$-arm classification in the next subsection rules out all outer attachments.

\subsubsection*{8.5.8. The remaining $B$ arm and the outer $A_0+2B$ merge}
For every single-$B$ arm set $P=T+6$; $0\le P\le20$ is its accumulated side cost. We show that $T\ne14$ and that $T=0$ implies $M=1,z\le3$. The first predecessor has $q=2,i=2$: $q=1$ permits no side, and a nonzero edge would have nonintegral $K-\gamma=3/2$.

\textit{Nonzero edge.} Here $\gamma=2K-3,M_J=K-3$ and $K\ge4$. Each side has multiplicity one and no $J$ roots by nonnegativity ($M_J<\gamma$). If there are $S$ nonzero sides and a possible zero side $h\in\{0,1\}$, then
\[
 P=2(K-3)(S+h/\nu),\quad a=\nu(2+S)+h,\quad b=Ka/\gamma.
\]
For $S\ge1$, $K\le13,S\le10$ and $\nu\mid\gamma-Kh$, a positive integer at most $\gamma$. The bounded enumeration, imposing integrality, coprimality, the $b$ congruence, $M<a$, and $\nu(1+S)+h\le b$, yields precisely
\[
\begin{array}{rrrr|rrrr}
K&\nu&h&S&j&M&z&P\\\hline
4&1&0&3&10&1&3&6\\
4&5&0&2&40&4&3/4&4\\
5&2&1&1&14&1&2&6\\
5&7&0&1&42&3&2/3&4\\
6&1&0&1&6&1&3&6
\end{array}
\]
If $S=0,h=1$, $\nu\mid K-3$, so $K=\nu u+3$, $u\ge1$. The equation for $b=1+\nu E$ reduces to $2\nu u(1-E)-u+6-3E=0$. For $E\ge2$ the left side is negative; thus $E=1,u=3$. This family has $M=1,z=3,P=6$. If $S=h=0$, the side-free formula with $z_G=3/2$ shows $E=1,K=3(\nu+1)/2$ with odd $\nu\ge5$, $3\nmid\nu$ (for $E\ge2$ the only integer in $(3/2,3)$ would require $\nu\mid1$). Here $j=4\nu,M=2,n=\nu,T=-6$. It cannot continue nonzero since $i\ge2\nu>6$. A zero predecessor must have $q=2$ and nonzero sides of multiplicity one. With parameter $\mu$ it has $M_J=\nu\gamma/2-3\mu/(2\nu)$, so integrality forces $\nu\mid\mu$. Its side condition gives $\gamma>3\mu$. Consequently $(\nu-1)/2<M_J/\gamma<\nu/2$, and any side cost is at least $i(\gamma-3\mu/\nu)/2>20$ since $i=2\nu\ge10$. Impossible.

\textit{Zero edge.} A nonzero side is required, $\gamma=2K-3\nu$, and $K=3\nu+r$ with $r\ge1$ by nonnegativity and the strict side inequality. Here $M_J=r<\gamma$, so all $S\ge1$ sides have no $J$ roots and $P=2rS\le20$. With $a=2+\nu S$, $b=1+\nu E$, the equation is $3\nu(E-S)+r(2E-S)=3$. The side inequality $\gamma>K$ gives $a>b$, hence $E\le S$. The distinct-root count $1+\nu S\le b$ gives $E\ge S$, so $E=S$, $rS=3$. Both families $(r,S)=(1,3),(3,1)$ have $M=1,z=3,P=6$.

These are all first states. Those of cost six have $M=1$, so every unary ancestor is side-free, nonzero, retains $M=1$, and cannot increase $z$. The cost-zero family has no continuation by the preceding argument. For cost four, $T=-2$ and $j/M\ge10$ exclude nonzero ancestry. A zero predecessor can add only a nonnegative multiple of $i=j/q$, which is one of $10,20,40$ or $14,42$. The only positive increments within the remaining budget sixteen are ten or fourteen; a zero increment is also possible. In every case the new $j/M$ is at least twenty (by $M<a$ and $q\mid M_G$), while the remaining budget is at most sixteen and $T$ is $-2,8$ or $12$. No further positive increment or nonzero attachment is then possible. Thus neither total $P=6$ nor $P=20$ follows from cost four. This proves both promised restrictions on $T$; no cutoff on unary chain length is used.

\textit{Outer merge.} Let $i=14m$ as in the preceding subsection and $q$ be the remaining $B$-arm multiplicity. If the mixed child is zero, equality of the two $M_J$ formulas gives $T_B=i\gamma(qm-n_B)-14q\nu$, divisible by fourteen. Since $-6\le T_B\le14$ and $T_B\ne14$, it is zero, hence $M_B=1,z_B\le3$. Then $q=1$ and the recurrence requires $z_B=2\nu\ge4$, impossible. If the mixed child is nonzero, $i\mid14$ forces $m=1,i=14,M_J=K-3=\gamma-1$. If $B$ is nonzero, $T_B$ is again a multiple of fourteen, hence zero; then $q=1$ and $\gamma-1=n_B\gamma$, impossible.

Only a zero $B$ attachment at index fourteen remains. For $j/M\le14$ at most two unary predecessors can occur, since $j/M$ at least doubles at each step from the initial two. The first-state families above show that the only state with $j/M\le7$ permitting a second is the cost-six state $j=6,M=1,z=3$. Its second predecessor has $q=1,\nu=2,j=12,M=1$, which cannot match fourteen (whether or not its $K$ is admissible). The first states with $j/q=14,q\mid M$ are exactly
\[
\begin{array}{rrrrrrr}
K_G&\nu_G&n_G&M_{JG}&j&q&z_G\\\hline
5&2&2&2&14&1&2\\
18&5&1&3&14&1&3\\
12&7&7&9&28&2&3/2\\
5&7&7&2&42&3&2/3
\end{array}
\]
For $q=1$ the recurrence would require $\nu z_G=2$, impossible at $\nu\ge2$. For the last two rows solve the two linear equations
\[
 K-(K-2)/q=\nu z_G,\quad K-3=n_GK+\nu(M_{JG}-n_GK_G)/\nu_G.
\]
They yield respectively $\nu=21/17,7/3$, neither integral. Thus all outer attachments are impossible. This concludes the four negative-tree exclusions, conditional on the common polynomial-bracket and ramification budget and the imported split rules.


\textbf{Proposition 8.4 (conditional).} Under the hypotheses of Theorem 1.1 and the imported final-chart and two-weight expansion results used in Section 8, there is no complex plane Keller map of geometric degree 14. The local separation and pole-order arguments apply to all twelve shapes. Table 7 contradicts every birational case; the block allocation excludes all other covers or reduces them to the rational-composition exclusions of Section 8.4.2 or the four proper quadratic cases just contradicted. \hfill$\square$

\textbf{Combined conditional conclusion.} Under the stated imported hypotheses, geometric degrees $9,10,11,12,13,14$ are excluded. This conclusion is conditional on applicability of the preprint framework, including its local expansions and the normal-form reduction for each of the six prescribed degrees. No unconditional exclusion or independent referee verification is claimed.
\subsection*{8.6. Relation to earlier work and limits of the extension}
The numerical conclusions investigated here are contained in the stronger claim $d\ge20$ of [A, Theorem 2], which also starts from Jaswal's framework. The approaches differ in several displayed steps: [A] uses a discriminant bound on ramification (Lemma 6) and lower bounds on field degrees (Propositions 7--8), whereas here the birational comparison is based on the repeated blow-up genus bound and explicit ramification recursions. Both approaches enumerate branch patterns, and both use a version of Lemma 8.1. The comparison has been made against the public text of [A]; the full Lean case proofs have not been reviewed. Thus no claim of priority or wholly novel method follows from the comparison. The aim is a reproducible alternative conditional derivation and a precise identification of intermediate-field obstructions. The conditional exclusions for degrees 12--14 are now stated in the manuscript; their local hypotheses and all six conclusions remain subject to independent mathematical scrutiny.


\section*{Appendix A. Verification procedure and reproducibility} 

The companion archive contains the text source of this manuscript, the exact arithmetic code and the complete raw outputs. The scripts and raw outputs are in the anc/ folder. Run the following commands with anc/ as the working directory; stored control outputs use the .log extension. Python 3.12 was used; the computations use only the standard library, in particular \texttt{fractions.Fraction}, integer arithmetic and memoization. No random sampling, floating-point comparisons of rational split values, or fitting to the reported minima is used. The infinity sentinel in the x-side recursion is taken only as an impossible-cost marker. 
\begin{verbatim}
python unified_y.py > replay_y.jsonl
python unified_xside.py > replay_xside.jsonl
python audit_n9.py --threshold 60 > audit_n9_T60.txt
python audit_n9.py --threshold 100 --controls > audit_controls_T100.txt
python audit_checks.py > audit_checks.txt
python verify_certificate.py > certificate_verification.txt
\end{verbatim}

The first command computes the relaxed T=100 table and then W with the strict local gcd condition and terminal \ensuremath{\alpha}-divisibility test. The output includes the terminal pair, witness tree, lower ramification and genus estimates, number of retained states, and the tail-aware lower bound. The x-side output contains minimizing relaxed witnesses. A control run on (84,28) is retained to show explicitly that its x-side bound would not suffice, and that the strict y-side pass is material. The degree-nine control code additionally enumerates every local chain to establish uniqueness for (80,32) below T=60. An independent witness checker verifies all 128 stored y-side witnesses (including 22 retained strict W representatives), the 18 summary rows, and all four x-side witnesses. This does not check every discarded path. Its success does not replace re-running the exhaustive searches. The raw outputs show the d=4 through 8 shape and split checks from [N], even though they are not needed for the theorem. 

\textbf{What the certificate means.} The finite proof in Lemma 4.1 and Lemma 5.3 is essential. Re-running the program confirms the minima in the stated necessary-condition models, not the imported Puiseux and approximate-root results themselves. The strongest computational assertion is the absence of any model candidate below the indicated bound (after the justified filters); an arithmetic witness is not a geometric witness. All algebraic and topological assumptions remain open to the same independent scrutiny as in a conventional conditional paper. 

\textbf{Corrections and extension relative to [N].} The denominator gcd argument now applies at every split and removes the inadmissible S3 pole shape. The merge bound uses the sum of all children's weights; an inner merge need not have M\ensuremath{\ge}2. The algebraic elimination of \ensuremath{\nu} handles the potentially singular denominator and the sole-zero case. The total-degree filter uses the actual total degrees in the minimal normal form. Positivity at direct pole attachment is checked strictly before accepting local records. The separation proof distinguishes a pole preceded by a unary arm from a direct zero attachment at a merge, including the nested three-pole cases. The genus proof handles arbitrary h\ensuremath{\le}3 uniformly by successive blow-ups and isolates the nonbirational cases. For degree ten the additional x-side recursion uses the residue argument at height 1, minimal denominators, the integral-truncation Jacobian estimate and exact representative-orbit counting. Degree eleven uses the prime degree and requires no analogous extra x-side pass. \section*{Appendix B. Extension computations}
The additional scripts in \texttt{anc/extension/} can be run from that directory with Python 3.12:
\begin{verbatim}
python relaxed_enumeration.py 12
python relaxed_enumeration.py 13
python relaxed_enumeration.py 14
python xside_fast.py 180 100 13 2
python xside_fast.py 200 100 13 2
python verify_extension.py
python verify_d12_jet.py
python verify_pole_allocations.py
python verify_d14_local.py
python d14_negative_merge_checks.py
python d14_BB_arm_checks.py
python d14_AABB_checks.py
\end{verbatim}
These runs regenerate necessary-condition data. The supplementary source notes provide the local case arguments and the existing AI audit records; their status is summarized in the package README. No claim is made that a Python check verifies the local algebraic geometry.
\section*{References} 

[J] M. Jaswal, \textit{Plane Keller maps of geometric degree six, seven and eight}, Hexagon 2612.01596v1, 13 December 2026. \url{https://hexagonmath.org/2612.01596v1}. The exact version is the one assumed in this paper. 

[GGHV] J. A. Guccione, J. J. Guccione, R. Horruitiner, C. Valqui, \textit{Increasing the degree of a possible counterexample to the Jacobian Conjecture from 100 to 108}, arXiv:2204.14178v1 (2022), Theorem 2.1. https://arxiv.org/abs/2204.14178v1. 

[N] \textit{Plane Keller maps of geometric degree nine}, supplied revised working manuscript \texttt{n9-rev.pdf}, January 2027, \S{}\S{}2--6 and Appendix A. Unpublished source manuscript; used for the original conditional framework and the regression computations. 

[A] Anonymous, \textit{A Counterexample to the Plane Jacobian Conjecture Has Degree at Least 220}, Hexagon 2701.01637v1, January 2, 2027. \url{https://hexagonmath.org/2701.01637v1}.

[M] V. Moskowicz, \textit{There are no Keller maps having prime degree field extensions}, arXiv:2407.13795v1 (2024). \url{https://arxiv.org/abs/2407.13795v1}. Cited for its stated claim; not used as a premise of our proofs.

[W] Z. Wang, \textit{The geometric-degree-nine case of the plane Jacobian problem}, Zenodo, \url{https://doi.org/10.5281/zenodo.25859530}. Bibliographic entry as reported in [A, reference 10].

\end{document}